\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs,geometry,tikz}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\bd}{\partial}
\newcommand{\sm}{\smallsetminus}

\title[The Akbari--Kano conjecture and modulo orientations]{The Akbari--Kano Conjecture and\\
Modulo Orientations of Signed Graphs}
\author{Amir Jafari}
\address{New Uzbekistan University, Tashkent, Uzbekistan}
\email{a.jafari@newuu.uz}
\date{}
\subjclass[2020]{Primary 05C70, 05C21. Secondary 05C22, 05C40}
\keywords{Regular graph, $\{1,4\}$-factor, Gallai--Edmonds decomposition,
signed graph, modulo orientation, nowhere-zero flow}
\begin{document}
\begin{abstract}
Every $5$-regular graph, allowing loops and parallel edges, has a
spanning subgraph in which every degree is one or four. This proves
the degree-five case of the Akbari--Kano conjecture. The proof uses
the Gallai--Edmonds decomposition to choose the vertices of degree
four. Han, Li, Luo, Shi and Zhang proved that a modulo
$r$-orientation of a signed graph implies a modulo $3$-orientation
for odd $r\ge7$. We prove their conjectured case $r=5$ by showing
that it is equivalent to the factor theorem. For every odd $r\ge7$,
the step from $r$ to $r-2$ fails even for simple $3$-connected
signed graphs of arbitrarily large girth. For odd $r\ge3$ and positive even $k\le 2r/3$, a prescribed
modulo $r$-orientation lifts to an integer flow with values in
$\{k,k-r\}$ if the bridge tree of each component has at most
$r-3k/2+2$ leaves. This bound is sharp.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Can we colour the edges of a $5$-regular graph red and blue so that
every vertex sees four edges of one colour and one of the other?
A perfect matching gives an immediate solution. Colour its edges
red and the rest blue. When no perfect matching exists, we have to
let the minority colour vary from vertex to vertex.

All graphs are finite. A \emph{pseudograph} may have loops and
parallel edges. We count the two ends of a loop separately.
An \emph{$A$-factor} is a spanning subgraph whose degrees belong to
$A$. Thus the red and blue edges in our question form two
complementary $\{1,4\}$-factors.

\begin{theorem}\label{main}
Every $5$-regular pseudograph has a $\{1,4\}$-factor.
\end{theorem}

For simple graphs this is the degree-five case of a conjecture of
Akbari and Kano \cite{AK} on $\{t,r-t\}$-factors of $r$-regular
graphs of odd degree. Axenovich and Rollin \cite{AR} disproved the
general conjecture. Bernshteyn et al.\ \cite{BK} singled out the
degree-five case as Conjecture~1.4 and studied a smallest
counterexample. The two-colour formulation also answers their
Question~1.6 for nonempty graphs. We use the numbering of the
preprint in \cite{BK}.

There is a useful arithmetical way to read the question. Give red
edges the label $1$ and blue edges the label $-1$. At a vertex with
$j$ red incidences the sum is $2j-5$, so
\[
 2j-5\equiv0\pmod 3\quad\Longleftrightarrow\quad j\in\{1,4\}
 \qquad(0\le j\le5).
\]
Thus Theorem~\ref{main} also proves the zero-sum $3$-magic
labelling conjecture of Akbari, Rahmati and Zare \cite{ARZ}. Dong and Wang's argument in
\cite[Theorem~2.1]{DW} uses the assertion that every $5$-regular graph has a
perfect matching. To see the difficulty, delete the edges of a
spanning $P_3\cup 2K_2$ from $K_7$. The result has one vertex of
degree four and six of degree five. Join the deficient vertices of
five disjoint copies to a single new vertex. The resulting graph is
$5$-regular, but deleting the new vertex leaves five odd components. A perfect matching could reach only one of them from that vertex.

\subsection*{From factors to signed graphs}
In a signed graph each edge is positive or negative. An
\emph{orientation} assigns a direction to each incidence. A positive
edge points out at one end and in at the other. A negative edge
points out at both ends or in at both ends. These rules also apply
to loops. The \emph{imbalance} at a vertex is the number of outward
incidences minus the number of inward incidences. In a
\emph{modulo $r$-orientation} every imbalance is divisible by $r$.

On an all-negative $5$-regular graph, pointing every incidence
outwards gives a modulo $5$-orientation. The calculation above
identifies a modulo $3$-orientation with a $\{1,4\}$-factor.
What makes this special case useful is that it captures the whole
problem, even when both edge signs occur and the degrees vary.

\begin{theorem}[Descent to three]\label{descent}
Let $r\ge5$ be odd. Every signed graph with a modulo $r$-orientation
has a modulo $3$-orientation.

More precisely, at each vertex of the given orientation partition
the incidences into pairs of opposite directions and groups of $r$
incidences pointing the same way. For any such partitions there is a
new orientation in which each pair still cancels and each group has
imbalance $3$ or $-3$.
\end{theorem}

One can always form the partitions by pairing inward and outward
incidences until only one direction remains. Han, Li, Luo, Shi and
Zhang \cite[Theorem~C]{Han} proved the existence statement for
$r\ge7$. The case $r=5$ is their Conjecture~5.4.
Section~\ref{sec:descent} proves its equivalence to
Theorem~\ref{main}. Starting at a group, follow edges
through the prescribed pairs until a group is reached again. Reversing the entire trail changes
just two contributions to the groups, exactly as selecting one edge
does in the factor problem.

Does the same conclusion hold for other odd target moduli? For
ordinary graphs one can pass to every smaller odd modulus at least
three \cite[Proposition~5.5]{Han}. The next result answers the general question for signed
graphs in the negative \cite[Problem~5.7]{Han}.

\begin{theorem}\label{adjacent}
For every odd $r\ge7$ and every integer $g\ge3$ there is a simple
$3$-vertex-connected $r$-regular graph of girth at least $g$ whose
all-negative signing has a modulo $r$-orientation and has no
modulo $(r-2)$-orientation.
\end{theorem}

Thus three is the only odd modulus at least three that can always
be reached from every larger odd modulus. Theorems~\ref{descent}
and~\ref{adjacent} concern orientations. In particular, a modulo
$5$-orientation requires the same unit magnitude on every edge.
A general nowhere-zero flow over $\mathbb Z_5$ also allows the
residues $\pm2$.

\subsection*{From congruences to equalities}
Fix an orientation. An \emph{integer flow} assigns an integer to each
edge so that the sum of the outward values equals the sum of the
inward values at every vertex. A \emph{nowhere-zero $k$-flow} has
$0<|g(e)|<k$ everywhere. On signed graphs, bridges can obstruct
the passage from a modulo $3$-orientation to a nowhere-zero $3$-flow.
Combining descent with the congruent lifting results of
\cite[Section~4]{JSM} gives the following consequence. We give
a direct proof in Section~\ref{sec:flows}.

\begin{corollary}\label{intmain}
Suppose a signed graph has a modulo $r$-orientation for some odd
$r\ge3$. Choose one path in each connected component. There is an
integer flow $g$ with
\[
 |g(e)|\in
 \begin{cases}
 \{1,2\} & \text{if $e$ is not a bridge},\\
 \{2\} & \text{if $e$ is a bridge on a chosen path},\\
 \{2,4\} & \text{for every other bridge}.
 \end{cases}
\]
In particular, there is a nowhere-zero $3$-flow if all the bridges
of each component lie on one path.
\end{corollary}

Given a modulo $3$-orientation, we can require $g(e)\equiv1\pmod3$
on every edge in that orientation. The lifting step is already
implicit in \cite[Theorem~4.3]{JSM}. Theorem~\ref{descent} supplies
the missing passage from modulus five to three.

For larger moduli, how much branching can a lift tolerate?
Section~\ref{sec:lift} gives a sharp answer for the two values
$k$ and $k-r$. For odd $r\ge3$ and even $0<k\le 2r/3$, the direct estimate from
\cite[Theorem~4.3]{JSM} is sharp when $k=2$ or $r-3k/2\le1$.
In all remaining cases the count in Theorem~\ref{lift} improves it.

\subsection*{How the factor proof works}
A useful way to simplify a graph is to remove a set of vertices and
join the loose ends in pairs. Even a simple graph can acquire a loop
in this way. Allowing loops keeps the induction within the same class.
It also gives useful flexibility. At a vertex with one loop we may
select either one or two of the three remaining edges, completing the
second choice with the loop.

Imagine first trying to match the graph after deleting its loops.
Tutte's theorem identifies the obstruction. Some set $A$ separates
more odd components than it has vertices. A matching can use a vertex of $A$ only once. A factor can use
an unlooped vertex four times. Can we reach all the components that
need an edge? The difficulty is that we must take the three extra
incidences at a vertex together.

\smallskip\noindent
\emph{Local bounds.}
Sections~\ref{sec:conv}--\ref{sec:pieces} prepare two ways to recognise a
part of a smallest counterexample that can be replaced by a smaller
graph. A set of at least two unlooped vertices must have at least seven
edges leaving it. A bipartite subgraph on at least three unlooped
vertices must leave at least eleven incidences unused. The second
bound sees edges omitted inside the set, which the first bound misses.

\smallskip\noindent
\emph{Choosing the degrees.}
Section~\ref{sec:network} uses the Gallai--Edmonds decomposition to
specify $A$ and the components to be served. We choose demands on $A$
so that all demands can be placed and the largest shortage $\delta$
among sets of mandatory components is as small as possible.
A positive shortage singles out a minimal set $T$ of components.
At every neighbour of $T$ still asking for just one edge, an increase
must be prevented by a set with at most two units of spare capacity.

\smallskip\noindent
\emph{Counting the obstruction.}
Sections~\ref{sec:blocks} and~\ref{sec:count} study these sets of small
surplus. Sets of surplus one organise the overlaps between sets of
surplus two. This lets us count each vertex once. The shortage gives
a positive total of $15\delta$ in \eqref{total}, while the two local
bounds force the same total to be nonpositive. The few exceptional
cases are derived by hand in Lemma~\ref{list}.

\section{Changing the modulus of a signed orientation}\label{sec:descent}

The passage from a signed graph to a regular graph can be made
before any of the matching arguments. In this section we use
Theorem~\ref{main} only for the step from five to three. Its proof
in Sections~\ref{sec:conv}--\ref{sec:count} is independent of this
section.

\subsection{A factor criterion}
Let $r>s\ge3$ be odd and put $t=(r-s)/2$. The set of relevant
degrees is
\[
 A_{r,s}=\{j\in\{0,\ldots,r\}:r-2j\equiv0\pmod s\}
        =\{j\in\{0,\ldots,r\}:j\equiv t\pmod s\}.
\]
It contains $t$ and $r-t$. If $r<3s$ these are the only possibilities,
since $r-2j$ is odd and lies between $-r$ and $r$.

Han et al.\ \cite[Construction~3.2 and Proposition~3.3]{Han}
obtain a regular signed graph from which the original graph can be
recovered by contracting positive edges. Here we use a direct
pairing of incidences. It lets us specify the cancellations that
will survive the change of modulus.

\begin{proposition}\label{criterionodd}
The following statements are equivalent.
\begin{enumerate}
\item[(i)] Every signed graph with a modulo $r$-orientation has a
modulo $s$-orientation.
\item[(ii)] Every $r$-regular pseudograph has an $A_{r,s}$-factor.
\item[(iii)] Every simple $r$-regular graph has an $A_{r,s}$-factor.
\end{enumerate}
In passing from \textup{(ii)} to \textup{(i)}, we may preserve the
cancellation of every pair in any partition as in
Theorem~\ref{descent}. If we can use a $\{t,r-t\}$-factor in
\textup{(ii)}, we can also give each group imbalance $\pm s$.
\end{proposition}

\begin{proof}
Assume (i). On any $r$-regular pseudograph give every edge a negative sign and point
every incidence outwards. This is a modulo $r$-orientation. In a
modulo $s$-orientation select the edges pointing out at both ends.
The selected degree $j$ at a vertex satisfies $2j-r\equiv0\pmod s$.

Conversely, assume (ii) and start with a modulo $r$-orientation of any signed graph
and fix the partitions. Regard the incidences themselves as vertices
of an auxiliary graph. Join the two ends of each edge, and also join
the two members of each local pair. An incidence in a group has
degree one. Every other incidence has degree two. The components
are therefore paths between group incidences and cycles without
group incidences. Two parallel joins can form a cycle of length two.

Make one vertex for each group and one edge for each path, joining
the groups of its two ends. A path returning to the same group gives
a loop. The resulting pseudograph is $r$-regular. Take the factor
in (ii). For each selected edge reverse all original edges along
the corresponding path. Leave the cycles unchanged. Reversal
preserves edge signs, and the two members of a local pair are
reversed together or left together. In a group of selected degree
$j$, exactly $j$ incidences change direction. The new imbalance
is therefore $\pm(r-2j)$, as required. With no groups the original
orientation is already balanced.

Clearly (ii) implies (iii). To see the reverse, replace each vertex
by a copy of $K_{r-1,r}$ and attach its $r$ old incidences to distinct
vertices in the larger class. In particular, a loop becomes an edge
between two distinct vertices of this class. The result is simple
and $r$-regular. This use of a complete bipartite graph and the
following degree count are adapted from Axenovich and Rollin
\cite[Section~3 and proof of Theorem~5]{AR}.

Take a factor as in (iii). In each copy subtract the selected degree
sum on the smaller class from that on the larger. The internal
bipartite edges cancel. The difference counts selected old
incidences, twice for a selected old loop. It is congruent to
$rt-(r-1)t=t$ modulo $s$, so the selected old edges give (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{descent} and the equivalence at five]
Take $s=3$. When $r=5$ we have $A_{5,3}=\{1,4\}$, so
Proposition~\ref{criterionodd} identifies \cite[Conjecture~5.4]{Han}
with Theorem~\ref{main}. In particular, each group of five
incidences has either one or four of its members reversed.

For $r\ge7$ use the factor theorem of Akbari and Kano \cite{AK},
as stated for pseudographs in \cite[Theorem~1.3(b)]{BK}.
It gives a $\{t,r-t\}$-factor when $0<t<r/2$ and either $t$ is
even or $t\ge r/3$. For $r=7$ we have $t=2$, and for $r\ge9$ we
have $t=(r-3)/2\ge r/3$. Thus in every case we obtain the exact
group imbalances asserted in Theorem~\ref{descent}.
\end{proof}

We can now relate the two problems for every pair of odd moduli.

\begin{corollary}\label{allpairs}
For odd $r>s\ge3$, universal descent from $r$ to $s$ is equivalent
to the existence of a $\{t,r-t\}$-factor in every $r$-regular
pseudograph, where $t=(r-s)/2$. It holds whenever $r\equiv s\pmod4$
or $r\ge3s$.
\end{corollary}
\begin{proof}
For $r<3s$ use $A_{r,s}=\{t,r-t\}$. For $r\ge3s$ we have
$t\ge r/3$, so the factor theorem just cited gives both assertions.
The congruence condition makes $t$ even.
\end{proof}

This removes the bridgelessness assumption in
\cite[Proposition~5.6]{Han}. The next construction explains what
can go wrong when the difference of the moduli is twice an odd
number.

\subsection{Counterexamples with high connectivity and large girth}
Axenovich and Rollin \cite[Theorem~5]{AR} proved that for odd
$t\ge1$ and odd $r\ge(t+1)(t+2)$ some $r$-regular graph has no
$\{t,r-t\}$-factor. Taking $t=1$ already disproves the general
monotonicity in \cite[Problem~5.7]{Han}. We give a construction
in the same range that also controls vertex connectivity and girth.
We use the observation about loops in the proof of
\cite[Theorem~4.1]{BK} to force the majority colours at successive
vertices on an odd cycle to alternate.

\begin{theorem}\label{oddcycle}
Let $t,a,r$ be positive odd integers with $t<a$ and $(t+1)a<r$.
For every integer $g\ge3$ there is a simple $a$-vertex-connected
$r$-regular graph of girth at least $g$ with no $\{t,r-t\}$-factor.
Its all-negative signing is modulo $r$-orientable and is not
modulo $(r-2t)$-orientable.
\end{theorem}

\begin{proof}
\emph{The obstruction.}
We first build an $r$-regular pseudograph $M$. Take $a$ vertices
$x_i$ indexed cyclically modulo $a$ and a vertex $z$ joined once
to each $x_i$. For each $i$ do the following.
\begin{itemize}
\item Give $x_i$ another $t$ neighbours of its own, each joined to
$x_i$ by $a$ parallel edges.
\item Add a vertex $y_i$ joined to $x_i$ by $(a+1)/2$ edges and to
$x_{i+1}$ by $(a-1)/2$ edges.
\end{itemize}
When $t=1$, $a=3$ and $r=7$ this gives Figure~\ref{fig:seven}.
The degree at $x_i$ is now $(t+1)a+1$, and every other degree is
$a$. These numbers are odd and at most $r$, so we can complete
all degrees to $r$ with loops.

Suppose the edges can be coloured red and blue with $t$ incidences
of one colour and $r-t$ of the other at every vertex. At each
vertex with $a$ nonloop incidences these incidences must include
both colours. Indeed, if they were monochromatic, the other colour
would occur an even number of times, at most $r-a<r-t$. It could
not occur $t$ times either, since $t$ is odd.

At $x_i$ each of the $t$ private bundles therefore uses at least
one incidence of the minority colour. This accounts for all $t$.
In particular all edges from $x_i$ to $y_{i-1}$ and $y_i$ have
the majority colour at $x_i$. Since $y_i$ must see both colours
on its nonloop edges, the majority colours at $x_i$ and $x_{i+1}$
differ. This is impossible in a cyclic sequence of odd length.

\emph{The cuts.}
Every cut of $M$ separating two nonempty sets of vertices has
size at least $a$. If it separates the $x_i$, there are at least two changes
of side in their cyclic order. Each costs at least $(a-1)/2$
edges at its $y_i$, and at least one edge at $z$ crosses. If all
$x_i$ are on the same side, any vertex on the other side supplies
$a$ crossing edges.

\emph{Replacing the vertices.}
Choose a simple bipartite $r$-regular, $r$-vertex-connected graph
$B$ of girth greater than $g$. We justify this choice below.
Delete a vertex $v$ of $B$. The two classes of $B-v$ differ in
size by one, and its $r$ deficient vertices are all in the larger
class. Use a fresh copy of $B-v$ at each vertex of $M$, attaching
the old incidences bijectively to these deficient vertices. Call
the resulting simple $r$-regular graph $J$.

Since $a\ge t+2$ and $r>(t+1)a$, we have $r>3t$. For $s=r-2t$
this says $r<3s$, so $A_{r,s}=\{t,r-t\}$. The difference of
degree sums in Proposition~\ref{criterionodd} works unchanged
for $B-v$. Hence a factor of the indicated type in $J$ would give
one in $M$. The all-negative signing has the all-out modulo
$r$-orientation, and a modulo $s$-orientation would give the
forbidden factor.

Deleting fewer than $a$ vertices leaves each copy of $B-v$
connected, since $a\le r-1$. It destroys fewer than $a$ edges
between copies, as each vertex has at most one old incidence.
The cut bound for $M$ now gives connectivity. Finally two distinct
neighbours of $v$ have distance at least $g-1$ in $B-v$, since a
shorter path would close through $v$ to a cycle of length at most
$g$. A cycle using an old edge must traverse such a path, and
a cycle using no old edge lies in one copy. Thus $J$ has the
required girth.

\emph{The auxiliary graph.}
For completeness let $W$ consist of the words of length at most
$g$ on $r$ letters with no equal consecutive letters, including the
empty word. Define an involution $\pi_i$ on $W$ by deleting a final
$i$ if present, and otherwise appending $i$ if there is room. In
the remaining case fix the word. Take the Cayley graph of the
subgroup of $\operatorname{Sym}(W)\times\mathbb Z_2$ generated by
the $r$ involutions $(\pi_i,1)$, with these generators. It is simple,
connected and $r$-regular, and the second coordinate gives a
bipartition. A nonempty product of at most $g$ generators with no
consecutive repetition moves the empty word in the first coordinate.
Hence the girth exceeds $g$. Permutations of the alphabet permute
the generators transitively by conjugation. Together with translations
they act transitively on the edges. Watkins's theorem \cite{Watkins}
on connected edge-transitive graphs gives vertex connectivity $r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{adjacent}]
Take $t=1$ and $a=3$ in Theorem~\ref{oddcycle}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line width=.55pt,
 major/.style={circle,fill=black,draw=black,inner sep=0pt,minimum size=5.5pt},
 minor/.style={circle,fill=white,draw=black,inner sep=0pt,minimum size=5.5pt},
 every label/.style={font=\small,inner sep=2pt}]
\node[major,label=right:$x_0$] (x0) at (0,1.85) {};
\node[major,label=below:$x_1$] (x1) at (-2.35,-1.15) {};
\node[major,label=below:$x_2$] (x2) at (2.35,-1.15) {};
\node[minor,label=above left:$y_0$] (y0) at (-1.175,.35) {};
\node[minor,label=below:$y_1$] (y1) at (0,-1.15) {};
\node[minor,label=above right:$y_2$] (y2) at (1.175,.35) {};
\node[minor,label=above right:$z$] (z) at (0,-.2) {};
\node[minor] (p0) at (0,3.15) {};
\node[minor] (p1) at (-3.85,-1.15) {};
\node[minor] (p2) at (3.85,-1.15) {};
\draw (z)--(x0) (z)--(x1) (z)--(x2);
\draw (x0) to[bend left=12] (y0) to[bend left=12] (x0);
\draw (x1) to[bend left=10] (y1) to[bend left=10] (x1);
\draw (x2) to[bend left=12] (y2) to[bend left=12] (x2);
\draw (y0)--(x1) (y1)--(x2) (y2)--(x0);
\draw (x0)--(p0) to[bend left=30] (x0) to[bend left=30] (p0);
\draw (x1)--(p1) to[bend left=26] (x1) to[bend left=26] (p1);
\draw (x2)--(p2) to[bend left=26] (x2) to[bend left=26] (p2);
\end{tikzpicture}
\caption{The obstruction $M$ for $r=7$ and $t=1$. Each white vertex
has two loops, omitted here. Each black vertex has degree seven
without loops.}\label{fig:seven}
\end{figure}

Figure~\ref{fig:seven} shows the first failed step, from seven to
five. At each black vertex the three edges to its private neighbour
use up the unique minority incidence. The three white vertices
$y_i$ would then force the three black vertices to have pairwise
different majority colours. Yet Theorem~\ref{descent} still takes
the same graph from seven to three.

\section{Conventions and the replacement lemma}\label{sec:conv}

\subsection{The counterexample}
Assume that Theorem~\ref{main} fails. Throughout Sections~\ref{sec:conv}
to~\ref{sec:count}, $G$ is a counterexample with the least number of
vertices among all $5$-regular pseudographs, and $H$ is the graph
obtained from $G$ by deleting its loops. A vertex has degree $5$, $3$
or $1$ in $H$. We call it \emph{full}, \emph{cubic} or \emph{pendant}
accordingly, and \emph{looped} in the last two cases. A set $F$ of
edges of $H$ is \emph{admissible} if
\[
 d_F(v)\in\{1,4\}\ \text{($v$ full)},\qquad d_F(v)\in\{1,2\}\
 \text{($v$ cubic)},\qquad d_F(v)\in\{0,1\}\ \text{($v$ pendant)}.
\]
To lift an admissible set to $G$, add the loop at each cubic vertex
of selected degree two and both loops at each pendant vertex of
selected degree zero. This gives a $\{1,4\}$-factor. Conversely, deleting
the loops of any factor gives an admissible set. Thus $H$ has no such
set. Admissibility is preserved by complementation in $E(H)$.
We write $[\mathcal P]$ for the
number $1$ or $0$ according as the statement $\mathcal P$ holds or not.

\subsection{Shores, ports and patterns}
For $Q\subseteq V(H)$ let $\bd Q$ consist of the edges with exactly one
end in $Q$. A \emph{shore} is a nonempty proper vertex set. It is \emph{full} if
all its vertices are full, and \emph{nontrivial} if it has at least two
vertices. Since all degrees of $H$ are odd,
\begin{equation}\label{parity}
 |\bd Q|\equiv |Q| \pmod 2 .
\end{equation}

Let $Q$ be a shore and let $F_0$ be a set of edges with both ends in $Q$,
the \emph{retained} edges. Unless we say otherwise, $F_0$ consists of
all edges inside $Q$. A \emph{port} is an end, at a vertex of $Q$, of an
edge that is not retained. Thus each edge of $\bd Q$ gives one port,
and an edge inside $Q$ that is not retained gives two. Several ports may
lie at the same vertex. A \emph{pattern} assigns $0$ or $1$ to each port.
We call the ports with value $1$ \emph{selected}. A pattern \emph{extends}
if there is a set $F\subseteq F_0$ such that, for every $v\in Q$, the
number $d_F(v)$ plus the number of selected ports at $v$ is an admissible
degree for $v$. If a pattern extends, so does the complementary pattern.

\subsection{Replacements}
A \emph{replacement} partitions the ports of $Q$ into pairs and groups
of five. Remove the vertices of $Q$, their loops and the retained edges.
Keep the edges carrying ports as loose segments. Join the ports of
each pair, and attach the five ports of each group to a new vertex
of its own.

Here is a precise convention for these joins. Regard every incidence
of a loose segment at a surviving vertex, and every attachment at a
new vertex, as a separate terminal. Each port now has two connections,
one from its old edge and one from its join. Thus the segments and
joins form paths between terminals and cycles without terminals.
Replace each path by a single edge. If its terminals belong to the
same vertex, this edge is a loop. Discard only the cycles without
terminals. Each surviving vertex keeps its five incidences and each
new vertex has five, so the resulting pseudograph $G'$ is $5$-regular.

\begin{lemma}[Replacement]\label{replace}
Let a replacement of $Q$ have fewer groups than $Q$ has vertices. Then
some pattern that is constant on every pair and has exactly one or four
selected ports in every group does not extend.
\end{lemma}
\begin{proof}
Take a $\{1,4\}$-factor of $G'$, which exists by minimality. Give every
port on a path the value of its replacement edge in the factor, and
every port on a discarded cycle the value zero. The values agree on
each pair and on the two ports of any one old edge. Each group has one
or four selected ports, since a selected loop at a new vertex uses two
of its terminals.

Suppose this pattern extends by $F\subseteq F_0$. Keep the selected
original edges of $H-Q$, restore each original edge carrying a
selected port, and add $F$. Each surviving vertex keeps exactly its selected incidences,
apart from the original loops that were deleted in passing to $H$.
In particular a selected replacement loop restores two incidences there. At vertices of $Q$ it gives the admissible degrees
of the extension. We have obtained an admissible set in $H$, a
contradiction.
\end{proof}

When testing a replacement we may allow the two ports of an omitted
internal edge to have different values. This only enlarges the list we
must extend. For a nonempty set of ports, complementation halves the list. We shall use three forms.
\begin{enumerate}
\item[(R1)] \emph{Five ports, one new vertex.} It suffices that every
pattern with exactly one selected port extends.
\item[(R2)] \emph{$2m$ ports in $m$ pairs, $m\le 5$.} It suffices that
every pattern selecting at most $\lfloor m/2\rfloor$ of the pairs extends.
\item[(R3)] \emph{Pairs and new vertices together.} The patterns to be
examined are listed where they occur.
\end{enumerate}

\subsection{Matching tools}
For a bipartite multigraph with classes $X,Y$, a set $U$ in one class and
a vertex $y$ of the other, $d_U(y)$ is the number of edges between $U$
and $y$, and $N(U)$ is the set of neighbours of $U$.

\begin{lemma}[Hall's theorem with capacities]\label{hall}
Let nonnegative integers $a_x$ $(x\in X)$ and $c_y$ $(y\in Y)$ be given.
There is a set $F$ of edges with $d_F(x)=a_x$ for all $x$ and
$d_F(y)\le c_y$ for all $y$ if and only if
\[
 \sum_{x\in U}a_x\ \le\ \sum_{y\in Y}\min\{c_y,d_U(y)\}\qquad(U\subseteq X).
\]
If moreover $\sum_x a_x=\sum_y c_y$, then $d_F(y)=c_y$ for all $y$.
\end{lemma}
\begin{proof}
Direct the edges from $X$ to $Y$ with capacity one, add a source with
arcs of capacity $a_x$ to $X$ and a sink with arcs of capacity $c_y$
from $Y$. A cut that keeps $U\subseteq X$ on the side of the source has
capacity at least $\sum_{x\notin U}a_x+\sum_y\min\{c_y,d_U(y)\}$, with
equality for the best choice on $Y$. Apply the integral max-flow
min-cut theorem.
\end{proof}

For unit demands and capacities we recover Hall's theorem. In
particular, two classes of equal size admit a perfect matching if
$|N(U)|\ge |U|$ for every subset $U$ of one class.

We recall two standard results for general graphs \cite{LP}. Write
$o(J)$ for the number of odd-order components of a graph $J$.
Tutte's theorem says that $J$ has a perfect matching exactly when
$o(J-U)\le |U|$ for every $U\subseteq V(J)$. For the Gallai--Edmonds
theorem let $D$ consist of the vertices missed by at least one
maximum matching of $J$. Put $A=N_J(D)\sm D$ and let $C$ be the
remaining vertices. Then
\begin{itemize}
\item each component of $J[D]$ is \emph{factor-critical}, meaning
that the deletion of any one vertex leaves a perfect matching,
\item $J[C]$ has a perfect matching, and every nonempty subset
$U\subseteq A$ has neighbours in at least $|U|+1$ components of $J[D]$,
\item the number of vertices missed by a maximum matching is the
number of components of $J[D]$ minus $|A|$.
\end{itemize}
In particular, when a matching can cover all but one vertex in a graph
of odd order, the vertices which can be left out are precisely those
in $D$, and $J[D]$ has $|A|+1$ components.

\section{Small cuts}\label{sec:cuts}

When all internal edges are retained, the two sides of a cut can be
treated separately. For a shore $Q$ let $\mathfrak p(Q)$ be the set of patterns on the ports
of $\bd Q$ that extend over $Q$, all edges inside $Q$ being retained.
It is closed under complementation. A pattern on $\bd Q$ is also a
pattern for the complementary shore, and $H$ has an admissible set if and
only if $\mathfrak p(Q)$ and $\mathfrak p(V(H)\sm Q)$ have a common
element. So these two sets are disjoint for every shore $Q$.

\begin{lemma}[Bernshteyn et al.\ {\cite[Theorems 3.5 and 3.6]{BK}}]\label{basic}
The graph $H$ has the following properties.
\begin{enumerate}
\item[(a)] $H$ is connected and has no parallel edges.
\item[(b)] If $|\bd Q|\le3$ for a shore $Q$, then $Q$ or its complement
consists of a single looped vertex. In particular no cut has size two.
\item[(c)] No two looped vertices are adjacent, and $H$ has at most one
pendant vertex.
\item[(d)] $H$ has at least three cubic vertices.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $G$ were disconnected, a factor in each of its smaller
components would give a factor in $G$. Thus $G$ and $H$ are connected. Let $u,v$ be joined by $m\ge2$ parallel edges. Apply the
construction of Section~\ref{sec:conv} directly to $G$. Delete $u$ and $v$,
and pair the remaining $5-m$ edge ends at $u$ with those at $v$, loop
ends included. As in Lemma~\ref{replace}, a factor of the smaller
pseudograph gives values on these ends such that $u$ and $v$ have the
same number $s\le3$ of selected ends and the two ends of a loop agree.
Adding $j\in\{0,1,2\}$ of the parallel edges with $s+j\equiv1\pmod 3$
gives degree $1$ or $4$ at both vertices, a contradiction.

(b) Let $|\bd Q|\le3$ and suppose that both shores have at least two
vertices. By \eqref{parity} they have at least three if $|\bd Q|$ is
odd. We show that $\mathfrak p(Q)$ meets the corresponding set
$\mathfrak p'$ of the other shore. Each pseudograph used below is
$5$-regular and smaller than $G$, hence has a factor.

If $|\bd Q|=1$, attach to the port of $Q$ a new vertex with two loops.
So $\mathfrak p(Q)$ is not empty, and then it contains both patterns.
The same holds for $\mathfrak p'$. If $|\bd Q|=2$, join the two ports
of $Q$ by a new edge. So $\mathfrak p(Q)$ contains a constant pattern,
hence both, and so does $\mathfrak p'$. Let $|\bd Q|=3$. Attaching to
the three ports a new vertex with one loop shows that $\mathfrak p(Q)$
contains a pattern that is not constant. If $\mathfrak p(Q)$ contains no
constant pattern, it contains all six others. Indeed, for any port $k$,
join the other two ports by a new edge and attach to $k$ a new vertex
with two loops. The resulting pattern has equal values on the joined ports and
therefore the other value at $k$, and its complement is also present.
The same holds for $\mathfrak p'$. Hence either both sets contain the
constant patterns, or one of them contains all patterns that are not
constant and the other contains one of these.

So one shore is a single vertex, which has degree $|\bd Q|$. By
\eqref{parity} this degree is $1$ or $3$.

(c) Two adjacent pendant vertices would form the whole connected
graph $H$, and their joining edge would be a perfect matching. For two
nonadjacent pendant vertices, delete them and pair their two ports.
Every pattern extends, contrary to Lemma~\ref{replace}. A
pendant vertex and a cubic neighbour form a shore with two cut edges,
contrary to (b). Let $u,v$ be adjacent cubic vertices. Take
$Q=\{u,v\}$, retain the edge $uv$, and pair each of the two ports at
$u$ with one at $v$. A pattern that is constant on pairs selects the
same number $s$ of ports at $u$ and $v$. It extends by taking $uv$
when $s=0$ and omitting it when $s=1$ or $2$. This contradicts
Lemma~\ref{replace}.

(d) A perfect matching is admissible, so $H$ has none. The order of $H$
is even. By Tutte's theorem and parity there is a set $S$ such that
$H-S$ has at least $|S|+2$ components of odd order, and
$S\neq\emptyset$ by (a). Let $K$ be such a component. Then $|\bd K|$ is
odd, and $V(H)\sm K$ has more than one vertex. By (b) either
$|\bd K|\ge5$, or $K$ is a single cubic vertex, or $K$ is the pendant
vertex. At most $5|S|$ edges leave $S$. So if $c'$ of these components
are single cubic vertices, then $5(|S|+2)-2c'-4\le5|S|$, that is,
$c'\ge3$.
\end{proof}

By (d), the complement of a shore that contains at most one cubic vertex
and no pendant vertex has at least two vertices. With (b) and
\eqref{parity} this gives the two facts that we use constantly.
\begin{equation}\label{odd5}
\parbox{0.85\textwidth}{Let $K$ be a nonempty vertex set consisting of full vertices and at most
one cubic vertex. Unless $K$ is a single cubic vertex, its cut has size
at least four, and at least five when $|K|$ is odd.}
\end{equation}

Our first local bound will often apply to a union of several components
and their neighbours. Its proof turns a cut of size four or six into a
matching problem on the ports themselves.

\begin{proposition}[Seven cut edges]\label{smallcuts}
Every nontrivial full shore $Q$ has $|\bd Q|\ge7$.
\end{proposition}
\begin{proof}
Let $Q$ be a nontrivial full shore with $b=|\bd Q|\le6$ and with $|Q|$
as small as possible. Then $b\ge4$ by \eqref{odd5}, and every full shore
properly contained in $Q$ has at least seven cut edges, or is a single
vertex. All matchings below are matchings of $H[Q]$. For
$U\subseteq Q$ let $p(U)$ be the number of ports of $Q$ at vertices of
$U$ and $e(U)$ the number of edges inside $U$.

\smallskip\noindent\emph{A count.} Let $U\subseteq Q$ and let
$K_1,\dots,K_m$ be vertex sets of distinct components of $H[Q]-U$ of
odd order, and $C$ the union of some further components. An edge of
$\bd K_i$ or $\bd C$ ends in $U$ or is a cut edge of $Q$ with its port
outside $U$. There are $5|U|-p(U)-2e(U)$ edges from $U$ to $Q\sm U$, and
$|\bd K_i|\ge5$ by \eqref{odd5}. Hence
\begin{equation}\label{cutcount}
 5m+|\bd C|\ \le\ 5|U|+b-2p(U)-2e(U).
\end{equation}

\smallskip\noindent\emph{The case $b=5$.} Here $|Q|$ is odd. Let $v$ be
a vertex with a port and $v\in U\subseteq Q$. By \eqref{cutcount},
$H[Q]-U$ has at most $|U|+3/5$ components of odd order, and their number
has the parity of $|Q|-|U|$. Hence it is at most $|U|-1$. This is
exactly Tutte's bound on $H[Q]-v$ with the set $U\sm\{v\}$ deleted.
Consequently $H[Q]-v$ has a perfect matching. Every pattern with one
selected port extends, contrary to (R1).

\smallskip\noindent\emph{The case $b\in\{4,6\}$.} Now $|Q|$ is even.
By \eqref{cutcount}, $o(H[Q]-U)\le |U|+6/5$. The two integers
$o(H[Q]-U)$ and $|U|$ have the same parity, so Tutte's theorem gives
a perfect matching of $H[Q]$.

Call two ports \emph{compatible} if they lie at distinct vertices
$v,w$ and $H[Q]-v-w$ has a perfect matching. A partition into
compatible pairs would allow the empty pattern and every pattern
selecting one pair, contradicting (R2). We claim that every port is
compatible with at least $b/2$ others. This suffices. Indeed, if a
maximum matching of the compatibility graph misses two ports, they
are nonadjacent. Each matched edge can account for at most two of
their incident edges, since otherwise it could be replaced by two
edges. The sum of their degrees is thus at most $b-2$.

Fix a port at $v$. The graph $H[Q]-v$ has odd order and a matching
missing one vertex. Let $D'$ be the set of vertices missed by some
maximum matching of it, $A'$ the set of neighbours of $D'$ outside $D'$,
and $C'$ the rest. By the Gallai--Edmonds theorem, $H[Q]-v-A'$ has
exactly $|A'|+1$ components inside $D'$, they have odd order, and $C'$
has even order. Put $U=A'\cup\{v\}$. By \eqref{cutcount} with $m=|U|$,
\[
 |\bd C'|\ \le\ b-2p(U)-2e(U)\ \le\ b-2 .
\]
If $C'$ were not empty, it would be a nontrivial full shore properly
contained in $Q$ with at most four cut edges. So $C'=\emptyset$ and
$p(U)\le b/2$. Every port outside $U$ lies at a vertex $w\in D'$, and a
maximum matching of $H[Q]-v$ missing $w$ is a perfect matching of
$H[Q]-v-w$. So the fixed port is compatible with at least
$b-p(U)\ge b/2$ ports.
\end{proof}

\section{Bipartite pieces}\label{sec:pieces}

The cut bound ignores edges with both ends in the shore. When we
intend to match across two classes, an edge within one class is of
little use. Counting its two ends as unused gives the bound we need
for the matching argument.

\begin{definition}
A \emph{piece} consists of two disjoint sets $L,R$ of full vertices and a
set $F_0$ of edges of $H$ between $L$ and $R$. Its \emph{ports} are the
ports of $L\cup R$ when exactly the edges of $F_0$ are retained. There are
$5(|L|+|R|)-2|F_0|$ of them.
\end{definition}

An edge of $H$ inside $L\cup R$ that is not in $F_0$ thus accounts for two
ports. The number of ports is at least $|\bd(L\cup R)|$.

\begin{proposition}[Eleven ports]\label{newports}
Every piece on at least three vertices has at least eleven ports.
\end{proposition}

The proof occupies this section. Suppose the proposition fails, and
choose a piece $(L,R,F_0)$ on at least three vertices with at most ten
ports and with $|L|+|R|$ as small as possible. Take $|L|\le|R|$. In this
section \emph{neighbours} and \emph{degrees} refer to the bipartite graph
$(L\cup R,F_0)$. For a subset $U$ of one class let $N(U)$ be its set of
neighbours, $p(U)$ the number of ports at its vertices, and
\[
 f(U)=|N(U)|-|U| .
\]
We will repeatedly use submodularity on either class,
\[
 f(U\cap V)+f(U\cup V)\le f(U)+f(V).
\]
Indeed $N(U\cup V)=N(U)\cup N(V)$ and
$N(U\cap V)\subseteq N(U)\cap N(V)$. Equality holds precisely when
this inclusion is an equality.

\begin{lemma}\label{setup}
The chosen piece has the following properties.
\begin{enumerate}
\item[(a)] The pair of port counts $(p(L),p(R))$ is one of
$(4,4)$, $(2,7)$, $(0,10)$ and $(5,5)$.
\item[(b)] The piece has at least eight vertices. No vertex has more than
two ports, and none has two if there are at most nine ports in all. So
every vertex has at least three neighbours, $N(L)=R$ and $N(R)=L$.
\item[(c)] For every nonempty proper subset $U$ of $L$ or of $R$,
\begin{equation}\label{eleven}
 5f(U)+2p(U)\ \ge\ 11 .
\end{equation}
In particular $f(U)\ge3$ if $p(U)=0$, $f(U)\ge2$ if $p(U)\le2$,
and $f(U)\ge1$ if $p(U)\le5$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) and (b). A simple bipartite graph on $n$ vertices has at most
$\lfloor n^2/4\rfloor$ edges, and $5n-2\lfloor n^2/4\rfloor\ge11$ for
$3\le n\le7$. Thus deleting any one vertex still leaves a piece on
at least three vertices. Deleting a vertex with $p$ ports loses these
$p$ ports but creates $5-p$ at the other ends of its retained edges.
The net increase is $5-2p$. By minimality the new total must exceed
ten. This proves (b), and deleting any vertex with a port also shows
that the original total was at least eight. Such a vertex exists by
Proposition~\ref{smallcuts}. Now
\[
 8\le p(L)+p(R)\le10,\qquad p(R)-p(L)=5(|R|-|L|).
\]
The possible differences are $0,5,10$, giving exactly the list in (a).

(c) The sets $U$ and $N(U)$ with the edges of $F_0$ at $U$ form a
piece with fewer vertices, and with at least four by (b). It has
$p(U)$ ports at $U$ and $5|N(U)|-(5|U|-p(U))$ at $N(U)$.
The sum is $5f(U)+2p(U)$, so minimality gives \eqref{eleven}.
\end{proof}

Our default extension is a matching. A vertex with one selected port is
already served, so we delete it and match the remaining vertices.
Two selected ports at the same vertex change the problem. That vertex
must reach degree four, and we use Lemma~\ref{hall} to supply the two
additional edges. In the following four cases we construct replacements
with at most two new vertices. Extending every required pattern will
contradict Lemma~\ref{replace} and prove Proposition~\ref{newports}.

\subsection{At most nine ports}
\emph{Type $(4,4)$.} Pair each port at $L$ with a port at $R$. By (R2) we
must extend the patterns that select $i\le2$ pairs. Their $2i$ endpoints
are distinct. Delete them and seek a perfect matching of the rest. Let
$U$ be a nonempty set of remaining vertices of $L$. If $U=L$ then $i=0$
and $N(U)=R$. Otherwise $p(U)\le4-i$, and \eqref{eleven} gives
$f(U)\ge i$. So $U$ has at least $|U|$ remaining neighbours.

\smallskip\noindent\emph{Type $(2,7)$.} Pair each port at $L$
with a port at $R$ and form one group from the remaining five ports at
$R$. In this use of (R3), up to complementation a pattern selects one port of the group and
$i$ of the pairs. Delete the $i$ endpoints in $L$ and the $i+1$ endpoints
in $R$, which are distinct. The remaining classes have equal size. Let $U$
be any nonempty set of remaining vertices of $L$. If $U=L$, then
$i=0$ and $f(L)=1$. Otherwise $p(U)\le2-i$, so \eqref{eleven} gives
$f(U)\ge i+1$ for $i=0,1,2$. This covers even the whole remaining
left class when $i>0$. Hall's condition follows.

\subsection{Ten ports on one side}\label{ss:ten}
Now $|R|=|L|+2$ and no vertex of $L$ has a port. By Lemma~\ref{setup},
\begin{equation}\label{left3}
 f(U)\ge3\quad(\emptyset\ne U\subsetneq L),\qquad f(L)=2 .
\end{equation}

This also controls the other class. If $V\ne\emptyset$ and $N(V)\ne L$,
then $U=L\sm N(V)$ is a nonempty proper subset of $L$, since every
vertex has a neighbour. Now $|U|+3\le |N(U)|\le |R|-|V|$, giving
\begin{equation}\label{right1}
 f(V)\ge1\qquad(\emptyset\neq V\subseteq R,\ N(V)\neq L).
\end{equation}
Form two groups of five, placing one port of each two-port vertex
in each group before distributing the remaining ports. Up to
complementation a pattern selects
one port in each group, or four in one group and one in the other.

\smallskip\noindent\emph{One port in each group.} If the two selected
ports lie at distinct vertices, delete them. Hall's condition for the
rest is \eqref{left3}. If both lie at $y$, ask for retained degree $2$ at $y$,
degree $4$ at one vertex $x_0\in L$ and degree $1$ elsewhere. In
Lemma~\ref{hall}, with demands on $L$, the condition for $U\subseteq L$
reads $|U|+3[x_0\in U]\le|N(U)|+[d_U(y)\ge2]$. It follows from
\eqref{left3}, with equality for $U=L$ since $d_L(y)=3$. Both
classes have total prescribed degree $|L|+3$.

\smallskip\noindent\emph{Five selected ports.}
Let $s(V)$ count selected ports on $V\subseteq R$, writing $s(y)$ for
a singleton. At most one vertex can have two selected ports, since
one group contributes a single selected port. If there is such a
vertex, choose it as $v$. Otherwise we will choose $v$ among the five
vertices with a selected port.

We want final degree four at $v$ and one elsewhere. The demands for
retained edges on $R$ are $1-s(y)+3[y=v]$. Our choice of $v$ makes
all demands nonnegative, and they sum to $|R|-5+3=|L|$. Give each
vertex of $L$ capacity one. By Lemma~\ref{hall} it remains to prove
\begin{equation}\label{gtest}
 f(V)+s(V)\ \ge\ 3[v\in V]\qquad(V\subseteq R).
\end{equation}
When $N(V)=L$ the left side is $3+|R\sm V|-s(R\sm V)$. It is at
least three if $v\in V$, and at least two otherwise. For the other
nonempty sets, \eqref{right1} gives $f(V)\ge1$. Hence a vertex with
two selected ports works as $v$. It remains to consider
the case of five distinct vertices $y_1,\dots,y_5$ with selected
ports. Suppose none of them can serve as $v$. For each $i$ a violation
of \eqref{gtest} with $v=y_i$ gives a set $V_i$ satisfying
\[
 y_i\in V_i,\qquad N(V_i)\ne L,\qquad f(V_i)=1,\qquad s(V_i)=1 .
\]
By \eqref{eleven}, $V_i$ has at least three ports, so at least two of the
five ports that are not selected. We derive a contradiction in four
steps.

\emph{(1)} A nonempty set $V\subseteq R$ with $s(V)\le2$ has $f(V)\ge1$.
This is \eqref{right1} if $N(V)\neq L$. Otherwise $R\sm V$ contains three
of the $y_i$ and $f(V)=|R\sm V|-2$.

\emph{(2)} Let $V_i$ and $V_j$ meet, with $i\ne j$. Their intersection contains no
$y_k$. By (1) and submodularity, $f=1$ on $V_i\cap V_j$ and on
$V_i\cup V_j$. So $V_i\cap V_j$ has at least three ports, none of them
selected. Some two sets must meet, since five disjoint $V_i$ would
contain at least ten unselected ports and there are only five.

\emph{(3)} Let $K$ be the union of all nonempty intersections
$V_i\cap V_j$ with $i\ne j$. Any two of these intersections share an
unselected port, since each contains at least three of the five.
Successively applying (1) and submodularity gives $f(K)=1$, and then
$f(K\cup V_i)=1$ whenever $V_i$ meets $K$.

For all five indices put $P_i=V_i\sm K$ and let $h_i$ count the
retained edges from $P_i$ to $N(K)$. The $P_i$ are disjoint and
$y_i\in P_i$. If $V_i$ meets $K$, subtracting $f(K)=1$ from
$f(K\cup V_i)=1$ gives $|N(P_i)\sm N(K)|=|P_i|$. These two equally
large classes with their retained edges form a smaller piece. It has
$p(P_i)+h_i$ ports on each side, at least four per side if the two
classes are singletons and at least six per side otherwise by minimality.
If $V_i$ misses $K$, we still have $p(P_i)=p(V_i)\ge3$.

\emph{(4)} At least two of the $V_i$ meet $K$. Thus
$\sum_i(p(P_i)+h_i)\ge 2\cdot4+3\cdot3=17$. On the other hand,
$N(K)$ has $|K|+1$ vertices and uses $5|K|-p(K)$ incidences on
retained edges to $K$. Disjointness now gives
\[
 \sum_i\bigl(p(P_i)+h_i\bigr)
 \le (10-p(K))+\bigl(5+p(K)\bigr)=15,
\]
a contradiction.

\subsection{Five ports on either side}\label{ss:five}
Now $|L|=|R|$. By Lemma~\ref{setup}, $f(U)\ge1$ for every nonempty proper
subset $U$ of a class, and $f(U)\ge2$ if $p(U)\le2$. Pair the ports at
$L$ with the ports at $R$ by a bijection $\beta$, to be chosen. By (R2)
we must extend the patterns that select at most two pairs. If no pair is
selected we need a perfect matching, and if one pair is selected, a
perfect matching after its two endpoints are deleted. Both exist by
Hall's theorem, for every $\beta$. Let two pairs be selected, with ports
at $x_1,x_2\in L$ and at $y_1,y_2\in R$.

\smallskip\noindent\emph{(a) $x_1=x_2=x$ and $y_1=y_2=y$.} Ask for degree
$2$ at $x$ and $y$ and $1$ elsewhere. In Lemma~\ref{hall}, with demands
on $R$, the condition for $V\subseteq R$ is
$|V|+[y\in V]\le|N(V)|+[d_V(x)\ge2]$. It holds since $f(V)\ge1$ for
proper nonempty $V$ and $d_R(x)=3$.

\smallskip\noindent\emph{(b) $x_1=x_2=x$ and $y_1\neq y_2$.} For
$\{y,z\}=\{y_1,y_2\}$ ask for degree $2$ at $x$, $3$ at $y$, $0$ at $z$
and $1$ elsewhere. The condition for $V\subseteq R$ is
\[
 |V|-[z\in V]+2[y\in V]\ \le\ |N(V)|+[d_V(x)\ge2].
\]
It fails only for sets $V$ with $y\in V$, $z\notin V$, $f(V)=1$ and
$d_V(x)\le1$. Call such a set a \emph{witness against $y$}. It has at
least three ports by \eqref{eleven} and at most four, and
$|V|\ge2$ since $|N(V)|\ge3$. The piece on $V$ and $N(V)$ has
$5+2p(V)\le13$ ports. If a vertex of $N(V)$ had exactly one neighbour
in $V$, deleting it would leave a smaller piece on at least four
vertices with at most ten ports. Hence
\begin{equation}\label{twonbrs}
 \text{every vertex of $N(V)$ has at least two neighbours in $V$, and }
 x\notin N(V).
\end{equation}
Suppose there are witnesses $V$ against $y_1$ and $V'$ against $y_2$.
Each contains three of the five ports at $R$, so they meet, and
$D=V\cup V'\ne R$ because $x\notin N(D)$. By submodularity
$f(V\cap V')=f(D)=1$ and $N(V\cap V')=N(V)\cap N(V')$. The set
$V\cap V'$ contains neither $y_1$ nor $y_2$ and has at least three
ports. So it has exactly the three ports that are not selected, and
$p(D)=5$.

Put $X=V\sm V'$ and $M=N(V)\sm N(V')$. The equalities just proved
give $|M|=|X|>0$. Every vertex of $M$ has at least two neighbours
in $X$ by \eqref{twonbrs}, since it has none in $V'$. The smaller
piece on $X,M$ therefore has at least four vertices. Its two classes
have the same number of ports, at least six each by minimality.
The ports at $M$ count incidences unused by retained edges to $D$.
By symmetry there are at least six more at $N(V')\sm N(V)$.
Yet the total number of such incidences at $N(D)$ is only
\[
 5|N(D)|-(5|D|-p(D))=5f(D)+p(D)=10.
\]
Thus one of $y_1,y_2$ has no witness against it, and the pattern extends.

\smallskip\noindent\emph{(c) $x_1\neq x_2$ and $y_1=y_2$.} This is (b)
with the classes exchanged.

\smallskip\noindent\emph{(d) $x_1\neq x_2$ and $y_1\ne y_2$.} Here we
delete the four endpoints and need a perfect matching of the rest. Call
a $2$-set $\lambda$ of ports at $L$ and a $2$-set $\mu$ of ports at $R$ a
\emph{bad couple} if their four endpoints are distinct and no such
matching exists. In cases (a) to (c) every $\beta$ works. So it
suffices to find a bijection $\beta$ with $\beta(\lambda)\neq\mu$ for
every bad couple $(\lambda,\mu)$.

Let $(\lambda,\mu)$ be a bad couple with endpoints $x_1,x_2,y_1,y_2$. By
Hall's theorem there is a nonempty $U\subseteq L\sm\{x_1,x_2\}$ with
fewer than $|U|$ neighbours outside $\{y_1,y_2\}$. As $f(U)\ge1$ this
means $f(U)=1$ and $y_1,y_2\in N(U)$. Then $p(U)\ge3$, so $U$ contains
the three ports at $L$ outside $\lambda$, and each of $x_1,x_2$ has one
port. We claim that
\begin{equation}\label{twoports}
 \text{the ports at $N(U)$ are exactly the two ports of $\mu$.}
\end{equation}
Indeed, $L\sm U$ and $R\sm N(U)$ form a piece with fewer vertices than
ours and with at least three, because $x_1,x_2\in L\sm U$ and
$|R\sm N(U)|=|L\sm U|-1$. No edge of $F_0$ joins $R\sm N(U)$ to $U$. So
if $N(U)$ has $t$ ports, this piece has $5-t$ ports at $R\sm N(U)$ and
$5+(5-t)$ at $L\sm U$. Thus $15-2t\ge11$, and $t\ge2$ because $y_1$ and
$y_2$ have ports.

Now let $(\lambda,\mu')$ be a bad couple as well, with a set $U'$. Then
$U\cap U'$ contains three ports, $U\cup U'$ avoids $x_1,x_2$, and
submodularity gives $f(U\cup U')=1$. The proof of \eqref{twoports} applies
to $U\cup U'$ and shows that $N(U\cup U')$ has at most two ports. It
contains the ports of $\mu$ and of $\mu'$. So $\mu=\mu'$. Exchanging the
classes, each $\mu$ belongs to at most one bad couple. Hence there are
at most ten bad couples, and they match $2$-sets of ports at $L$ with
$2$-sets of ports at $R$ injectively.

Each bad couple rules out $2!\,3!=12$ of the $5!=120$ bijections.
Only ten bad couples could exclude all bijections. In that case the
four $2$-sets containing a fixed left port have four distinct partners.
Two of these partners intersect, since there are just five right ports.
The corresponding left sets also intersect in one port. A bijection
sending the common port to the common port and the other two ports to
their partners realises both couples. It was counted twice, so some
bijection remains. This proves Proposition~\ref{newports}. \qed

\subsection{Shores with one cubic vertex}

\begin{corollary}\label{onefour}
Let $Q$ be a nontrivial shore consisting of one cubic vertex $x$ and
full vertices. Then $|\bd Q|\ge5$.
\end{corollary}
\begin{proof}
By \eqref{odd5} we must exclude $|\bd Q|=4$. Then $|Q|$ is even, and
$|Q|\ge4$ because two adjacent vertices of degrees $3$ and $5$ have six
cut edges. We repeat the second half of the proof of
Proposition~\ref{smallcuts} with $b=4$. A component of odd order now has
at least five cut edges unless it is $\{x\}$, which has three, and $x$
sends only three edges. So \eqref{cutcount} becomes
\[
 5m+|\bd C|\ \le\ 5|U|+4-2p(U)-2e(U)+2\varepsilon-2[x\in U],
\]
where $\varepsilon=1$ if $\{x\}$ is one of the sets $K_i$ and
$\varepsilon=0$ otherwise. As before $H[Q]$ has a perfect matching.
Fix a port at $v$ and define $D',A',C'$ and $U=A'\cup\{v\}$ as before.
Then $|\bd C'|\le2+2\varepsilon$. If $\varepsilon=1$, then $C'$ is full
and Proposition~\ref{smallcuts} gives $C'=\emptyset$. If $\varepsilon=0$
the same follows from \eqref{odd5}. Therefore
\[
 p(U)\ \le\ 2+\varepsilon-e(U)-[x\in U].
\]
If $p(U)\le2$ for every choice of the port, then every port is
compatible with two others, the four ports can be divided into two
compatible pairs, and (R2) gives a contradiction as before.

Let $p(U)=3$ for some port. Then $\{x\}$ is a component,
$e(U)=0$, $x\notin U$, and equality holds in the count. Every other
component inside $D'$ has exactly five cut edges, so it is a single full
vertex by Proposition~\ref{smallcuts}. Thus $Q\sm\{x\}$ is the union of
two independent sets of full vertices, $U$ and $D'\sm\{x\}$. With all
edges between them it is a piece on $|Q|-1\ge3$ vertices, and its ports
are the at most seven edges of $\bd(Q\sm\{x\})$. This contradicts
Proposition~\ref{newports}.
\end{proof}

\section{Choosing the demands}\label{sec:network}

We now turn from replacements to the whole graph. Our aim is to serve
each odd component by one edge whenever its internal matching needs
help. The vertices on the other side must choose between two possible
degrees. We first fix these choices, so that ordinary network flow
applies. We then vary the choices to minimise the obstruction.

\subsection{Which components need an edge?}
Let $D$ be the set of vertices of $H$ that are missed by some maximum
matching, $A$ the set of vertices outside $D$ with a neighbour in $D$,
and $C$ the rest. Let $\mathcal K$ be the set of components of $H[D]$.
By the Gallai--Edmonds theorem \cite{LP}, every member of $\mathcal K$ is
factor-critical, $H[C]$ has a perfect matching, and every nonempty
$S\subseteq A$ has neighbours in at least $|S|+1$ members of $\mathcal K$.
In particular $A$ contains no pendant vertex. Edges leaving a member of
$\mathcal K$ end in $A$.

Let $\mathcal B$ be the bipartite multigraph with classes $A$ and
$\mathcal K$ that has one edge $aK$ for every edge of $H$ from $a$ to $K$.
For $S\subseteq A$ and $T\subseteq\mathcal K$ we write $d_S(y)$ and
$d_T(a)$ for the numbers of edges of $\mathcal B$ between $S$ and $y$,
and between $T$ and $a$. A factor-critical graph on more than one
vertex has minimum degree at least two, since deleting the only
neighbour of a leaf would isolate the leaf. Thus a pendant vertex in
$D$ forms a component on its own. We prescribe the following lower
and upper bounds on the number of selected edges from $A$ to each
component.
\begin{center}
\begin{tabular}{llcc}
\toprule
name & component $y\in\mathcal K$ & $\ell_y$ & $u_y$\\
\midrule
ordinary & all vertices full & 1 & 1\\
cubic & a single cubic vertex & 1 & 2\\
optional & a pendant vertex or a nonsingleton with a cubic vertex & 0 & 1\\
\bottomrule
\end{tabular}
\end{center}
Ordinary and cubic components are \emph{mandatory}. An ordinary
component $y$ has $5+B_y$ edges in $\mathcal B$, where $B_y=0$ if it is a
single vertex, and $B_y$ is even with $B_y\ge2$ otherwise, by
\eqref{parity} and Proposition~\ref{smallcuts}. A cubic component has
three. These names refer only to the requirements in our construction.
We will need just the implication that a solution of the system yields
a factor.

A \emph{demand vector} $b$ assigns to every full vertex of $A$ the value
$1$ or $4$ and to every cubic vertex of $A$ the value $1$ or $2$. A
vertex is \emph{low} if $b_a=1$ and \emph{high} otherwise, and
$b(S)=\sum_{a\in S}b_a$.

\begin{lemma}[Sufficiency of the degree system]\label{sufficient}
A demand vector $b$ and a set $F\subseteq E(\mathcal B)$ satisfying
\[
 d_F(a)=b_a\quad(a\in A),\qquad
 \ell_y\le d_F(y)\le u_y\quad(y\in\mathcal K)
\]
would give an admissible set of $H$. Hence no such pair exists in the
counterexample.
\end{lemma}
\begin{proof}
Take the edges of $H$ corresponding to $F$ and a perfect matching
of $H[C]$. The vertices in $A$ and the singleton components of $H[D]$
already have admissible degrees.

Consider a nonsingleton component $K$. If it receives one edge at $w$,
add a perfect matching of $K-w$. If it receives none, it is optional
and contains a cubic vertex $v$. Choose a neighbour $w$ of $v$ in $K$.
Take a perfect matching of $K-w$ and add the edge $vw$. This gives
degree two at $v$ and degree one everywhere else in $K$.
\end{proof}

\subsection{The two cut conditions}
For fixed demands there are two possible difficulties. A set of
vertices may ask for more edges than its neighbours can accept, or a
set of mandatory components may need more edges than its neighbours
can supply. The next lemma says these are the only difficulties.

\begin{lemma}\label{criterion}
For a demand vector $b$, a set $F$ as in Lemma~\ref{sufficient} exists
if and only if
\begin{align}
 b(S)&\le \sum_{y\in\mathcal K}\min\{u_y,d_S(y)\}&&(S\subseteq A),
 \label{upper}\\
 |T|&\le \sum_{a\in A}\min\{b_a,d_T(a)\}&&(T\text{ a set of mandatory
 components}).\label{lower}
\end{align}
\end{lemma}
\begin{proof}
Add a node $o$, arcs from $o$ to each $a\in A$ with lower and upper
bound $b_a$, the edges of $\mathcal B$ as arcs from $A$ to $\mathcal K$
with bounds $0$ and $1$, and arcs from each $y$ to $o$ with bounds
$\ell_y,u_y$. The sets $F$ correspond to the integral circulations. By
Hoffman's circulation theorem \cite[Theorem~11.2]{Schrijver} one exists if and only if, for all
$S\subseteq A$ and $W\subseteq\mathcal K$, the lower bounds of the arcs
entering $S\cup W$ do not exceed the upper bounds of the arcs leaving
it, and the reverse cut satisfies the analogous test. Writing $e$ for
the edge count between two sets, the two inequalities are
\[
 b(S)\le e(S,\mathcal K\sm W)+\sum_{y\in W}u_y,\qquad
 \sum_{y\in W}\ell_y\le b(S)+e(A\sm S,W).
\]
For fixed $S$ the right side of the first inequality is least when $W$
consists of the $y$ with $d_S(y)>u_y$. This gives \eqref{upper}. For
fixed $W$ the right side of the second is least when $S$ consists of
the $a$ with $d_W(a)>b_a$, and components with $\ell_y=0$ may be
removed from $W$ since they add nothing to the left side and can only
increase the minimum on the right when included. This gives \eqref{lower}.
\end{proof}

\subsection{Minimising the shortage}
Call $b$ \emph{feasible} if \eqref{upper} holds. The vector $b\equiv1$
is feasible, since $A$ can be matched into distinct components. For a
feasible $b$ and a set $T$ of mandatory components put
\[
 \varphi_b(T)=|T|-\sum_{a\in A}\min\{b_a,d_T(a)\},\qquad
 \delta(b)=\max_T\varphi_b(T).
\]
By Lemmas~\ref{sufficient} and~\ref{criterion}, $\delta(b)\ge1$ for
every feasible $b$. \emph{We fix a feasible $b$ for which
$\delta=\delta(b)$ is least, and then a set $T$ with $\varphi_b(T)=\delta$
that is minimal under inclusion.} Let $P$ be the set of vertices of $A$
with a neighbour in $T$, let $c$ be the number of cubic components in
$T$, and from now on let $N(S)$ denote the set of neighbours
\emph{in $T$} of a set $S\subseteq P$. For $S\subseteq P$ put
\[
 \sigma(S)=|N(S)|-b(S),\qquad
 \psi(S)=\sum_{y\in T}\min\{u_y,d_S(y)\}-b(S)=\sigma(S)+\kappa(S),
\]
where $\kappa(S)$ is the number of cubic components in $T$ with at
least two neighbours in $S$. Here we use that $H$ has no parallel edges.
We call $\psi(S)$ the \emph{surplus} of $S$. It is the capacity
available to $S$ within $T$, less the demand of $S$. The simpler
quantity $\sigma$ allows only one edge per neighbour. For example,
a cubic component with two neighbours in $S$ supplies one extra unit
to $\psi$, and a third neighbour adds no further capacity.

Both $\sigma$ and $\psi$ are submodular. Indeed, the contribution
$\min\{u_y,d_S(y)\}$ of a fixed component has decreasing marginal
increments as $S$ grows, and $b$ is additive. Taking all capacities
equal to one gives the same argument for $\sigma$. Also
$\psi\ge\sigma$ and $\psi(\emptyset)=0$.

\begin{lemma}\label{critical}
The following hold.
\begin{enumerate}
\item[(a)] $d_T(a)\ge b_a+1$ for every $a\in P$.
\item[(b)] $\sigma(S)\ge1$ for every nonempty $S\subseteq P$.
\item[(c)] Every low vertex of $P$ is full, and it lies in a set
$S\subseteq P$ with $\psi(S)\le2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $\varphi_b(T')<\varphi_b(T)$ for every proper subset $T'$ of $T$,
removing a nonempty $T_0\subseteq T$ from $T$ lowers the sum in
$\varphi_b$ by less than $|T_0|$.

(a) Take $T_0=\{y\}$ for any neighbour $y\in T$ of $a$. The sum
cannot drop at all, by integrality. Since removing $y$ removes at
least one edge at $a$, we must have $d_T(a)>b_a$.

(b) Take $T_0=N(S)$. By (a) the terms for vertices in $S$ drop
from $b_a$ to zero, so $b(S)<|N(S)|$.

(c) The function $\varphi_b$ is supermodular, because
$T'\mapsto\min\{b_a,d_{T'}(a)\}$ is submodular. So the sets with
$\varphi_b=\delta$ are closed under intersection. In fact, for any
two maximisers $T_1,T_2$,
\[
 2\delta\le\varphi_b(T_1\cap T_2)+\varphi_b(T_1\cup T_2)\le2\delta .
\]
Intersecting with our minimal $T$ shows that every maximiser contains
$T$. Let $a\in P$ be low and let $b'$ be obtained from $b$ by
raising $b_a$ to its high value. Then $\varphi_{b'}\le\varphi_b$
everywhere, and by (a) $\varphi_{b'}<\varphi_b$ on every set
containing $T$. Hence the maximum of $\varphi_{b'}$ is smaller
than $\delta$. The choice of $b$ forces $b'$ to violate \eqref{upper}
on some $W\subseteq A$, necessarily with $a\in W$. For
$b$ the two sides of \eqref{upper} at $W$ therefore differ by at most
$2$ if $a$ is full, and are equal if $a$ is cubic. Put $S=W\cap P$. The
vertices of $W\sm P$ have no neighbours in $T$, and \eqref{upper} for
$W\sm P$ shows that the components outside $T$ contribute at least
$b(W\sm P)$ to the right side at $W$. So $\psi(S)$ is at most that
difference. As $\psi(S)\ge\sigma(S)\ge1$, the vertex $a$ is full.
\end{proof}

\subsection{The shortage identity}
The natural unit in our edge count is five, the number of edges at a
singleton ordinary component. For $a\in P$ compare the $5b_a$
incidences suggested by its demand with the actual number going to
$T$. Define its \emph{weight} by
\[
 r_a=5b_a-d_T(a).
\]
By Lemma~\ref{critical}(a), a high vertex sends all its edges to $T$.
Its weight is $15$ if full and $7$ if cubic. For
a low vertex it is the number of edges at $a$ that do not go to $T$, and
$0\le r_a\le3$.

\begin{lemma}\label{lem:budget}
\begin{equation}\label{budget}
 \sum_{a\in P}r_a+\sum_{y\in T\text{ ordinary}}B_y\ =\ 2c-5\delta .
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{critical}(a), $\delta=|T|-b(P)$. Substitute
$b(P)=|T|-\delta$ in the edge count
\[
 \sum_{a\in P}(5b_a-r_a)=5(|T|-c)+3c+\sum_{y\in T\text{ ordinary}} B_y . \qedhere
\]
\end{proof}

In particular a positive shortage is impossible if $c=0$, since
all weights and all $B_y$ are nonnegative. Each cubic component
reduces the right-hand incidence count by two. The rest of the
argument shows that its three incident edges force enough weight
elsewhere to account for that saving.

\section{Cores, blocks and remainders}\label{sec:blocks}

A low vertex next to $T$ belongs to a set with surplus at most two.
Such sets may overlap, so summing their weights directly could count
one vertex several times. We first isolate the possible intersections.
Throughout Sections~\ref{sec:blocks} and~\ref{sec:count}, neighbours on
the component side and counts of ordinary or cubic components refer
to $T$ unless another set is specified. Cuts are always taken in $H$.

\subsection{Markers}
An ordinary component $y\in T$ with more than one vertex has $B_y\ge2$
edges more than a single full vertex. To count this excess exactly
once, add to $P$ for each such $y$ a new vertex $m_y$, its
\emph{marker}, with demand $b_{m_y}=0$, weight $r_{m_y}=B_y$ and one edge,
to $y$. Write $P^+$ for the enlarged set and call the vertices in $P$
\emph{real}. Include the marker edges when defining $N$, $\sigma$,
$\kappa$ and $\psi$ on $P^+$. The functions $\sigma$ and $\psi$ are
submodular, $\psi=\sigma+\kappa$, and
\begin{equation}\label{sigma1}
 \psi(S)\ \ge\ \sigma(S)\ \ge\ 1\qquad(\emptyset\neq S\subseteq P^+),
\end{equation}
by Lemma~\ref{critical}(b) if $S$ has a real vertex and because distinct
markers have distinct neighbours otherwise. A marker contributes its
weight without adding an edge to $H$ or $\mathcal B$. Identity \eqref{budget}
now reads
\begin{equation}\label{budgetplus}
 \sum_{x\in P^+}r_x\ =\ 2c-5\delta .
\end{equation}

\subsection{Where the sets overlap}
Every nonempty set has surplus at least one. Maximal sets of surplus one
give disjoint parts that can be shared by several larger sets.
All maximality here is with respect to inclusion.

\begin{definition}
A \emph{core} is a maximal subset of $P^+$ with $\psi=1$. A \emph{block}
is a maximal nonempty subset of $P^+$ with $\psi\le2$.
\end{definition}

\begin{lemma}\label{structure}
The following hold.
\begin{enumerate}
\item[(a)] Distinct cores are disjoint and have no common ordinary
neighbour.
\item[(b)] A block that meets a core, or has an ordinary neighbour in
common with it, contains it.
\item[(c)] Two distinct blocks that meet have their intersection inside
a core contained in both.
\item[(d)] Every marker lies in a core. A core or block with neighbour
$y$ contains the marker of $y$, if $y$ has one.
\item[(e)] Every low vertex of $P$ lies in a block.
\end{enumerate}
\end{lemma}
\begin{proof}
For $S_1,S_2\subseteq P^+$ that meet, submodularity and \eqref{sigma1}
give $\psi(S_1\cup S_2)\le\psi(S_1)+\psi(S_2)-1$. The same holds if they
are disjoint but have a common ordinary neighbour $y$, because $y$
contributes $1$ to $\psi(S_1\cup S_2)$ and $2$ to the sum. This gives (a)
and (b) by maximality. For (c), the union of two distinct blocks has
$\psi\ge3$, so a nonempty intersection has $\psi=1$ and lies in a
core. By (b) this core is in both blocks. For (d), $\psi(\{m_y\})=1$,
and adding $m_y$ to a set with
neighbour $y$ changes neither $N$ nor $b$. Finally (e) is
Lemma~\ref{critical}(c).
\end{proof}

The \emph{remainder} $X$ of a block $S$ consists of the vertices of $S$
that belong to no core. By (a) and (b), $S$ is the disjoint union of
$X$ and the cores it contains. By (d), $X$ consists of real vertices.
By (c), different blocks have disjoint remainders. Call a vertex
outside all blocks \emph{free}. Every core lies in a block, so by
(d) and (e) free vertices are real and high. We now have a partition
of $P^+$ into cores, nonempty remainders and free vertices.

\newpage
\subsection{Counting a core}
Let $Z$ be a core. Since $\psi(Z)=1$, \eqref{sigma1} gives
$\sigma(Z)=1$ and $\kappa(Z)=0$. Thus $|N(Z)|=b(Z)+1$, and each cubic
neighbour has just one edge from $Z$. We use the following notation.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
$q$ & total weight of $Z$, including its markers\\
$B(Z)$ & weight of the markers in $Z$\\
$u$ & number of cubic neighbours of $Z$\\
$H_Z$ & number of edges of $\mathcal B$ from $P\sm Z$ to ordinary neighbours of $Z$\\
\bottomrule
\end{tabular}
\end{center}
The quantity $H_Z$ limits how much contact the rest of the graph can
have with the ordinary neighbours of $Z$.

\begin{lemma}\label{core}
For a core $Z$ the following hold.
\begin{enumerate}
\item[(a)] $H_Z=5+q-4u$.
\item[(b)] Let $q\le4$. Then the real vertices of $Z$ are low, and
together with all vertices of the ordinary components next to $Z$
they form a full shore $F_Z$ with
\begin{equation}\label{corecut}
 |\bd F_Z|\ \le\ 5+2q-3u-B(Z),
\end{equation}
with equality if and only if no edge of $H$ joins two real vertices of
$Z$.
\item[(c)] $q\ge2$. If $q=2$, then $u=0$, $Z$ contains exactly one
marker, of weight two, and its real vertices have weight zero. In
particular $q\ge3$ if $u>0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) There are $b(Z)+1-u$ ordinary neighbours, and by
Lemma~\ref{structure}(d) those with a marker are the neighbours of the
markers in $Z$. So they have $5(b(Z)+1-u)+B(Z)$ edges in all. The real
vertices of $Z$ send $5b(Z)-(q-B(Z))$ edges to $T$, and $u$ of them go
to cubic components. Subtracting the edges supplied by the core gives
\[
 H_Z=5(b(Z)+1-u)+B(Z)-\bigl(5b(Z)-q+B(Z)-u\bigr)=5+q-4u .
\]

(b) A high vertex has weight at least seven, so every real vertex of
$Z$ is low and hence full. The ordinary neighbours are full as well.
Their union with the real vertices of $Z$ is nonempty, since even a
marker has an ordinary neighbour. It is a proper shore by
Lemma~\ref{basic}(d). At the ordinary components exactly $H_Z$ edges
leave $F_Z$. At the real vertices there are $u$ edges to cubic
components and $q-B(Z)$ incidences outside $T$. An edge joining two
real vertices of $Z$ uses two such incidences and contributes nothing
to the cut. Thus, writing $e_Z$ for the number of these internal edges,
\[
 |\bd F_Z|=H_Z+u+q-B(Z)-2e_Z .
\]
This proves \eqref{corecut} and its equality condition.

(c) Let $q\le2$. If $F_Z$ were a single vertex, it would be a real
vertex whose only neighbours in $T$ are two cubic components, and its
weight would be three. So $F_Z$ is a nontrivial full shore, and
Proposition~\ref{smallcuts} and \eqref{corecut} give
$7\le5+2q-3u-B(Z)$. Hence $u=0$ and $B(Z)\le2q-2$. If $Z$ has a marker,
then $2\le B(Z)\le q\le2$ and we are in the case described. Suppose $Z$
has no marker. Then $Z$ consists of $n=b(Z)$ low vertices, its
neighbours are $n+1$ single full vertices, and there are $5n-q$ edges
between them. They form a piece on $2n+1\ge3$ vertices with
$5(2n+1)-2(5n-q)\le9$ ports, contrary to Proposition~\ref{newports}.
\end{proof}

For example, if a core consists of a single marker $m_y$ of weight at most four, then
$q=B_y$, $u=0$ and $F_Z=V(y)$. All $5+B_y$ edges of the component
are counted by $H_Z$. This is why an ordinary component with seven
cut edges contributes two units of weight even when the core contains
no real vertex.

\newpage
\subsection{Counting a remainder}
Let $X$ be a nonempty remainder of a block $S$. Then $\psi(S)=2$,
since a block of surplus one is a core. By \eqref{sigma1},
$\kappa(S)\le1$. In particular, at most one cubic component in $T$
has two or more neighbours in $S$.

The edges from $X$ to $T$ fall into three classes, according as they
end at a cubic component, an ordinary neighbour of a core in $S$, or
another ordinary component. We record the parameters together.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
$k,\ k^+$ & number of cores in $S$ and number of these with $u>0$\\
$r$ & total weight of $X$\\
$t$ & number of edges from $X$ to cubic components in $T$\\
$h$ & number of edges from $X$ to ordinary neighbours of cores in $S$\\
$Y$ & set of all other ordinary neighbours of $S$ in $T$\\
$\eta$ & $1$ if a cubic component in $T$ has three neighbours in $S$, $0$ otherwise\\
\bottomrule
\end{tabular}
\end{center}
Each member of $Y$ has a neighbour in $X$ and is a single full vertex.
Indeed, if it had a marker, the marker would belong to $S$ and hence
to a core in $S$. Each of the $h$ edges contributes to $H_Z$ for a
unique core $Z$ of $S$, by Lemma~\ref{structure}(a).

\begin{lemma}\label{count}
For a nonempty remainder $X$ the following hold.
\begin{enumerate}
\item[(a)] $|Y|=b(X)+2-k-t+\eta$.
\item[(b)] $4t\le10-5k+5\eta+r+h$.
\item[(c)] If $\eta=1$, then $t\ge3-k^+$ and $|X|\ge3-k^+$.
\item[(d)] Let $r\le6$. Then $X$ consists of low vertices, and $X$, $Y$
and the edges between them form a piece with
\begin{equation}\label{smallb}
 10-5k+5\eta-3t+2(r+h)
\end{equation}
ports. So either this number is at least eleven, or one of the following
holds.
\begin{equation}\label{tiny}
\begin{array}{lll}
 |X|=1, & Y=\emptyset, & r+h+t=5,\\
 |X|=1, & |Y|=1, & r+h+t=4,\\
 |X|=2, & Y=\emptyset, & r+h+t=10.
\end{array}
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $\psi(S)=2$, the sum $\sum_{y\in T}\min\{u_y,d_S(y)\}$ equals
$b(X)+\sum_Zb(Z)+2$, the sum over the cores $Z$ in $S$. The ordinary
components contribute $|Y|+\sum_Z(b(Z)+1-u_Z)$ to it by
Lemma~\ref{structure}(a). A cubic component contributes the number of
its neighbours in $S$, except that one with three neighbours contributes
two. The total contribution from cubic components is $\sum_Zu_Z+t-\eta$.
Equating the two expressions gives (a).

(b) Partition the edges from $X$ to $T$ according to their other ends,
\[
 5b(X)-r
 =\underbrace{t}_{\text{cubic}}
  +\underbrace{h}_{\text{ordinary at cores}}
  +\underbrace{e_{\mathcal B}(X,Y)}_{\text{ordinary in }Y}.
\]
Each vertex of $Y$ has degree five. Inserting (a) gives
\[
 5b(X)-r-h-t\le5|Y|=5b(X)+10-5k-5t+5\eta ,
\]
which simplifies to (b).

(c) A cubic component has at most one neighbour in each core, and none
in a core with $u=0$. Its other neighbours in $S$ are distinct vertices
of $X$.

(d) A high vertex has weight at least seven. By (a),
$|Y|-|X|=2-k-t+\eta$. The piece has $r+h+t$ ports at $X$ and
$5|Y|-(5|X|-r-h-t)$ at $Y$. Add these counts and use
Proposition~\ref{newports}. If the piece has at most two vertices,
we obtain \eqref{tiny}. When both classes are singletons there is
exactly one retained edge, since the vertex in $Y$ has a neighbour
in $X$ and $H$ is simple.
\end{proof}

\newpage
\section{The final count}\label{sec:count}

\subsection{The balance}
We want to show that the total weight on $P^+$ is at least $2c$.
There are three edges at each of the $c$ cubic components, so it is
convenient to multiply this comparison by three. Give the value $2$
to every edge of $\mathcal B$ at a cubic component of
$T$, and the value $-3$ to every unit of weight in $P^+$. There are $3c$
such edges, so by \eqref{budgetplus} the total value is
\begin{equation}\label{total}
 6c-3(2c-5\delta)=15\delta>0 .
\end{equation}
Count the edge values at their endpoints in $P$. Each core contributes
$2u-3q$. For a nonempty remainder $X$ write
\[
 L=L(X)=2t-3r
\]
for its contribution. A free vertex is high, so its contribution is at most
$2\cdot5-3\cdot15$ if full and $2\cdot3-3\cdot7$ if cubic. Both are
negative. The partition of Section~\ref{sec:blocks} therefore gives
\begin{equation}\label{goal}
 \sum_{X}L(X)\ >\ \sum_{Z}\,(3q_Z-2u_Z).
\end{equation}
We shall prove the opposite inequality. Each remainder will \emph{send}
amounts to the cores of its block, along the $h$ edges that it has at
their ordinary neighbours. For a given core these edges are distinct
edges among the $H_Z=5+q-4u$ of Lemma~\ref{core}, because distinct
remainders are disjoint. It suffices that every remainder sends at
least $L$ in all (Lemma~\ref{rates}), and that every core receives at most
$3q-2u$ (Lemma~\ref{receive}).

\subsection{The exceptional remainders}
The constant $6/7$ comes from the lightest possible core. For $q=2$
we have $u=0$, so the core can receive six units along seven edges.
Sending $6/7$ on each edge would be safe at such a core. We first
determine when that rate fails to cover a remainder's contribution.

\begin{lemma}\label{list}
Let $X$ be a nonempty remainder with $L>6h/7$. Then its parameters
form one of the following seven rows.
\begin{center}\upshape
\begin{tabular}{ccccccl}
\toprule
row & $k$ & $\eta$ & $t$ & $r$ & $h$ & $L$\\
\midrule
1&1&0&2&0&3&4\\
2&1&1&2&0&4&4\\
3&1&1&3&0&5, 6&6\\
4&1&1&4&0&6, 7, 8, 9&8\\
5&1&1&4&1&5&5\\
6&1&1&5&0&10, 11&10\\
7&2&1&2&0&3&4\\
\bottomrule
\end{tabular}
\end{center}
In rows $1$ and $7$, $X$ is a single vertex and $Y=\emptyset$. In row
$7$ both cores have $u>0$. In row $5$, and in row $4$ with $h=6$, $X$
has two vertices. Consequently, if the core of a row with $k=1$ has
$u=0$, the row is $1$, $3$, $4$ with $h\ge7$, or $6$.
\end{lemma}
\begin{proof}
Put $d=2-k+\eta$. The assumption on $L$ and Lemma~\ref{count}(b)
give
\begin{equation}\label{range}
 14t>21r+6h,\qquad 4t\le 5d+r+h .
\end{equation}
Substituting the upper bound for $t$ into the first inequality gives
$7r+h<7d$. In particular
\[
 1\le d\le3,\qquad 0\le r<d,\qquad
 h<7(d-r),\qquad t<3d-\tfrac32r .
\]
The last bound follows by inserting the bound on $h$ into \eqref{range}.
Since $r\le2$, the piece in Lemma~\ref{count}(d) has
$|Y|-|X|=d-t$ and, whenever $|X|+|Y|\ge3$, satisfies
\begin{equation}\label{normalports}
 5d-3t+2(r+h)\ge11 .
\end{equation}
The only alternatives are the three small pieces in \eqref{tiny}.

\smallskip\noindent\emph{No core.}
Here $h=0$ and $2t>3r$. If $\eta=1$, then $d=3$ and
$t,|X|\ge3$ by Lemma~\ref{count}(c). But \eqref{normalports} gives
$3t\le4+2r\le8$. If $\eta=0$, then $d=2$ and
$10-3t+2r<11$. In the three cases of \eqref{tiny}, using
$|Y|-|X|=2-t$ gives respectively $(t,r)=(3,2),(2,2),(4,6)$.
None satisfies $2t>3r$.

\smallskip\noindent\emph{The case $d=1$.}
This covers $(k,\eta)=(1,0)$ and $(2,1)$. We have $r=0$,
$h\le6$, $t\in\{1,2\}$ and $3h<7t$. Inequality \eqref{normalports}
would require $2h\ge6+3t$, impossible for either value of $t$.
The alternatives in \eqref{tiny} give $(t,h)=(2,3),(1,3),(3,7)$.
Only $(2,3)$ survives, giving rows $1$ and $7$ with $|X|=1$.
In row $7$, Lemma~\ref{count}(c) forces $k^+=2$.

\smallskip\noindent\emph{One core and $\eta=1$.}
This is the only remaining case. Now $d=2$, $r\le1$, and
$t,|X|\ge2$ by Lemma~\ref{count}(c). Only the last small piece in
\eqref{tiny} is possible. It has $|X|=2$, $k^+=1$, $t=4$ and
$r+h=6$. These are row $4$ with $h=6$ and row $5$.

For all other pieces \eqref{normalports} requires $2h\ge1+3t-2r$.
If $r=1$, then $t\le4$ and
$9t-3\le6h<14t-21$. This forces $t=4$, but then $33\le6h<35$,
which contains no multiple of six. If $r=0$, the complete range is
\[
 2\le t\le5,\qquad
 \max\left\{4t-10,\left\lceil\frac{1+3t}{2}\right\rceil\right\}
 \le h\le\left\lfloor\frac{7t-1}{3}\right\rfloor .
\]
For clarity, the four substitutions are
\[
\begin{array}{c|rrrr}
t&2&3&4&5\\ \hline
\text{lower bound on }h&4&5&7&10\\
\text{upper bound on }h&4&6&9&11
\end{array}
\]
and give exactly the remaining entries of rows $2,3,4,6$.
Finally, if $k=1$ and $u=0$, then $\eta=1$ would require
$t\ge3$ and $|X|\ge3$. This gives the stated exclusions.
\end{proof}

\subsection{Two configurations that do not occur}
We return to replacements for the two smallest core weights. A
remainder of row $1$ consists of one low vertex $v$ of weight zero.
Three of its edges go to ordinary neighbours of its core and the
other two go to cubic components. Two such remainders will use six
edges at the same core. A remainder of row $1$ and one of row $3$
with $h=5$ would use eight, so a core of weight three needs particular
attention.

\begin{lemma}\label{restrictions}
Let $Z$ be a core with $u=0$.
\begin{enumerate}
\item[(a)] If $q=2$, no block with a remainder of rows $1$ to $6$
contains $Z$.
\item[(b)] If $q=3$, the blocks containing $Z$ do not include both a
remainder of row $1$ and a remainder of row $3$ with $h=5$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{core}, $H_Z=7$, the real vertices of $Z$ have weight
$0$, one ordinary neighbour $K_0$ of $Z$ has a marker, and
$|\bd F_Z|\le7$. So $|\bd F_Z|=7$ by Proposition~\ref{smallcuts}, and
these seven edges are the ones counted by $H_Z$. Suppose a remainder
$X$ as in (a) occurs. Since $u=0$, Lemma~\ref{list} excludes rows
$2,5$ and row $4$ with $h=6$. Since $h\le7$, we are left with rows
$1,3$ and row $4$ with $h=7$. In each case $r=0$.

Enlarge $F_Z$ to the full shore $F'=F_Z\cup X\cup Y$. Exactly $h$
of the seven original cut edges end in $X$. The vertices of $X$
send $t$ edges to cubic components. Of the $5|Y|$ incidences at $Y$,
exactly $5|X|-h-t$ go to $X$. Since $|Y|-|X|=1-t+\eta$, we get
\[
 |\bd F'|\le (7-h)+t+\bigl(5(|Y|-|X|)+h+t\bigr)
             =12+5\eta-3t .
\]
In row $1$ this is $6$ and in row $4$ it is $5$, contrary to
Proposition~\ref{smallcuts}. In row $3$ it is $8$, and the cubic
component $x$ with three neighbours in $S=Z\cup X$ has them all in $X$.
So $Q=F'\cup\{x\}$ has at most five cut edges, hence exactly five by
Corollary~\ref{onefour}. There are $7-h$ ports at the ordinary
neighbours of $Z$ and $h-2$ at $Y$.

\goodbreak
To apply (R1), select any one of these ports, say in the component
$K_1$. The set $N(S)$ consists of the ordinary neighbours of $Z$,
the members of $Y$ and $x$, since $x$ uses all $t=3$ cubic incidences.
Here $\kappa(S)=1$, so $\sigma(S)=1$ and $|N(S)|=b(S)+1$. The real
vertices of $S$ are all low and thus number $b(S)$. By
Lemma~\ref{critical}(b) every nonempty set $S'$ of them has at least
$|S'|+1$ neighbours. Deleting $K_1$ therefore leaves a perfect matching
between the real vertices and $N(S)\sm\{K_1\}$.

Use the corresponding edges of $H$. Every component in $N(S)$
now contains exactly one selected incidence from the matching or
the port. The only nonsingleton is $K_0$. Delete the vertex of
$K_0$ carrying that incidence and match the rest by factor-criticality.
This works also when $K_1=K_0$. Every vertex of $Q$ now has degree one,
contrary to (R1).

(b) Now $H_Z=8$. Let $v$ be a remainder of row $1$ at $Z$. If $Z$ has no
marker, it consists of $n$ low vertices with $n+1$ single full
vertices as neighbours and $5n-3$ edges to them. Together with $v$
this is a piece on $2n+2$ vertices with $5n$ edges and ten ports,
contrary to Proposition~\ref{newports}. So $Z$ has a marker. As $q=3$,
it has one, of weight two, for a component $K_0$ with seven cut edges,
and exactly one edge $e_0$ at a real vertex of $Z$ does not go to $T$.

Let $X$ be a remainder of row $3$ with $h=5$ at $Z$, with its set $Y$
and the cubic component $x$ all of whose neighbours are in $X$. Then
$|Y|=|X|-1$. The three edges from $v$ and five from $X$
to the ordinary neighbours of $Z$ account for all of $H_Z$. Write $Z_0=Z\cap P$ and let
$\mathcal O$ be the set of ordinary neighbours of $Z$. Consider the
following two classes in $\mathcal B$,
\[
 \Lambda=Z_0\cup\{v\}\cup X,\qquad
 \mathcal R=\mathcal O\cup Y\cup\{x\}.
\]
They have equal size since $|\mathcal O|=|Z_0|+1$ and
$|Y|=|X|-1$. The vertices of $\Lambda$ are all low.
Let $Q$ consist of $\Lambda$ and all vertices of components in
$\mathcal R$.

Exactly three edges leave $Q$ at $\Lambda$. One is $e_0$, which
cannot end in $\Lambda$ since all the other vertices there have
weight zero, and cannot end in $\mathcal R\subseteq T$. The other
two go from $v$ to cubic components distinct from $x$, whose three
neighbours all lie in $X$. No edge leaves $Q$ at $\mathcal O$ or
$x$. At $Y$ the remaining count is
$5|Y|-(5|X|-5-3)=3$. Thus the six ports split evenly between
$\Lambda$ and $Y$.

For a nonempty $U\subseteq\Lambda$ let $N'(U)$ be its set of
neighbours in $\mathcal R$, $f(U)=|N'(U)|-|U|$, and $p(U)$ the number
of ports at $U$. The $5|U|-p(U)$ other incidences at $U$ all go to
$N'(U)$, so in particular this neighbour set is nonempty. Add $U$ to
the union of the components in $N'(U)$. To count the cut, add the
degrees at $U$ and the cut sizes of those components, then subtract
$2(5|U|-p(U))$. The components have cut size five except for $K_0$
and $x$, with seven and three respectively. The resulting nontrivial
shore has exactly
\[
 5f(U)+2p(U)+2[K_0\in N'(U)]-2[x\in N'(U)]
\]
cut edges. This number is at least $7$ if $x\notin N'(U)$, by
Proposition~\ref{smallcuts}, and at least $5$ otherwise, by
Corollary~\ref{onefour}. In either case the cubic term cancels, leaving
\[
 5f(U)+2p(U)+2[K_0\in N'(U)]\ge7 .
\]
Since $p(U)\le3$, this gives $f(U)\ge0$ by integrality. If $p(U)\le2$
it gives $f(U)\ge1$.

Pair the three ports at $\Lambda$ with the three ports at $Y$. By (R2)
we must extend the empty pattern and the patterns selecting one pair.
For the empty pattern, Hall's theorem gives a perfect matching between
$\Lambda$ and $\mathcal R$ in $\mathcal B$. If one pair is selected,
delete its endpoints $w\in\Lambda$ and $y\in Y$. Every nonempty
$U\subseteq\Lambda\sm\{w\}$ has at most two ports, so $f(U)\ge1$.
The loss of $y$ therefore preserves Hall's condition. In both cases
each component in $\mathcal R$ contains the end of exactly one selected
edge or port. Complete the set inside $K_0$ as in (a). All vertices of $Q$ get
degree one. This contradicts (R2).
\end{proof}

\newpage
\subsection{Sending and receiving}
Call a core \emph{saturated} if $q=3$, $u=0$ and two remainders of row
$1$ are attached to it. They use six of its eight edges, so there
is no third. Each of the two requires four units. That leaves just
one unit of the allowance $3q-2u=9$ for the two remaining edges.
This explains the rate $1/2$ below.
\begin{itemize}
\item[(S1)] A remainder of rows $1$ to $6$ sends $L/h$ along each
of its $h$ edges to the ordinary neighbours of its core. A remainder
of row $7$ sends $4/3$ along each of its three edges.
\item[(S2)] Any other remainder sends, along each of its $h$ edges, the
amount $1/2$ if the edge goes to a neighbour of a saturated core, $1$
if it goes to a neighbour of a core with $u>0$, and $6/7$ otherwise.
\end{itemize}

\begin{lemma}\label{rates}
Every nonempty remainder sends at least $L$ in all.
\end{lemma}
\begin{proof}
For (S1) this is clear. A remainder under (S2) has $L\le6h/7$ by
Lemma~\ref{list}. So we may assume that it has an edge to a saturated
core and that $L>h/2$. By Lemma~\ref{count}(b),
\[
 L=2t-3r\ \le\ \frac h2+\frac{10-5k+5\eta-5r}2 .
\]
Hence $k=1$, or $k=2$, $\eta=1$ and $r=0$.

Let $k=1$. The core is saturated, so $h\le2$ and $k^+=0$. If $\eta=0$,
then $r=0$ and $L=2t\ge2$. If $\eta=1$, then $r\le1$ and $t\ge3$ by
Lemma~\ref{count}(c), so $L\ge3$. Both contradict $L\le6h/7\le12/7$.

Let $k=2$, so that $L=2t$ and $h\ge4t-5$. If both cores are saturated,
then $h\le4$, but $k^+=0$ gives $t\ge3$ and $h\ge7$. So one core is
saturated and at most two edges carry $1/2$. If the other core has
$u>0$, the remainder sends at least $h-1$, and $t\ge2$. For $t=2$,
$L=4\le6h/7$ gives $h\ge5$. For $t\ge3$, $h\ge4t-5\ge2t+1$. In both
cases $h-1\ge L$. If the other core has $u=0$, then $t\ge3$ and
$|X|\ge3$ by Lemma~\ref{count}(c), and $5-3t+2h\ge11$ by
Lemma~\ref{count}(d). So $h\ge8$ if $t=3$, and $h\ge4t-5$ if $t\ge4$.
The remainder sends at least $1+6(h-2)/7$, which is at least $2t$ in
both cases.
\end{proof}

\begin{lemma}\label{receive}
Every core $Z$ receives at most $3q-2u$.
\end{lemma}
\begin{proof}
No edge carries more than $4/3$. In rows $1$ to $6$ the quotient $L/h$
is at most $4/3$. So $Z$ receives at most $\frac43H_Z$, and by
Lemma~\ref{core}(a)
\[
 3q-2u-\tfrac43H_Z=\tfrac53\,(q+2u-4).
\]
This is not negative if $u>0$, since then $q\ge3$, and if $q\ge4$. By
Lemma~\ref{core}(c) two cases remain.

\emph{$u=0$, $q=2$.} Then $H_Z=7$ and $Z$ is not saturated. By
Lemma~\ref{restrictions}(a) and Lemma~\ref{list} no remainder under (S1)
sends to $Z$. So $Z$ receives at most $7\cdot6/7=6$.

\emph{$u=0$, $q=3$.} Then $H_Z=8$. By Lemma~\ref{list} the remainders
under (S1) at $Z$ have $(h,L)=(3,4)$, $(5,6)$, $(6,6)$, $(7,8)$ or
$(8,8)$. Two of them fit into eight edges only as $(3,4),(3,4)$ or as
$(3,4),(5,6)$, and the latter is excluded by
Lemma~\ref{restrictions}(b). In the former case $Z$ is saturated and
receives at most $4+4+2\cdot\frac12=9$. Otherwise there is at most
one remainder under (S1). With none, the bound is $8\cdot6/7$.
With one, the bound is $L+6(8-h)/7$. For the five pairs in the
order displayed, the numerators over seven are
$58,60,54,62,56$. Each is less than $63$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
By Lemmas~\ref{rates} and~\ref{receive}, the sum of $L(X)$ over the
nonempty remainders is at most the sum of $3q-2u$ over the cores. This
contradicts \eqref{goal}.
\end{proof}

\newpage

\section{Lifting a prescribed orientation to an integer flow}\label{sec:lift}

A modulo orientation balances incidences up to a multiple of the
modulus. We now ask when we can correct that multiple using just
two integer values on the edges. Throughout this section the
orientation is fixed. A negative value means flow against that
orientation. Write $d^+(v)-d^-(v)$ for the imbalance at $v$.

The \emph{bridge tree} of a connected graph is obtained by
contracting each component left after deletion of all bridges.
Its edges are precisely the bridges. A one-vertex tree has zero
leaves by convention. A tree has at most two leaves exactly when it
is a path, possibly of length zero. Equivalently, the bridges of
the original graph all lie on one path. Indeed, in each contracted
component along a tree path we can join the attachment vertices
by a simple path, possibly a single vertex.

For odd $r$ and even $k$ with $0<k<r$, put $h=r-k$. The two values
$k$ and $-h$ agree modulo $r$. On an all-negative $r$-regular graph
oriented outwards, using $-h$ on $j$ incidences gives sum
$k(r-j)-hj=r(k-j)$. A flow with these two values is therefore the
same as a $k$-factor. This explains the link with a result of
Kostochka, Raspaud, Toft, West and Zirlin \cite[Theorem~2.2]{KRTWZ}.
For even $k\le2r/3$, an $r$-regular graph with at most $r-3k/2+2$
bridges has a $k$-factor. We adapt their count of components
separated by one edge to a prescribed orientation and count leaves
of the bridge tree. A chain of any positive length has only two
leaves.

\begin{theorem}\label{lift}
Let $r\ge3$ be odd, and let $k$ be a positive even integer with
$k\le2r/3$. Fix a modulo $r$-orientation of a signed graph. If
each component has a bridge tree with at most
\[
 L(r,k)=r-\frac{3k}{2}+2
\]
leaves, there is an integer flow in the given orientation taking
values in $\{k,-(r-k)\}$. For every such $r,k$ the bound is sharp.
\end{theorem}

The reduction of signed equations to an ordinary factor problem
follows the idea of \cite[Lemma~22]{JNW}, where positive edges
are subdivided and negative loops are replaced by triangles.
Here we choose the subdivisions to keep the graph simple and the
number of leaves unchanged. The key to the bound is to use the
original imbalances once more, after the factor inequality has
been written down.

\begin{proof}
Work in one connected component and set $h=r-k$, which is odd.

\smallskip\noindent
\emph{Reduction to a simple all-negative graph.}
Replace each negative edge by a path of length three and each
positive edge by a path of length four, using distinct new internal
vertices. For a loop close the path at the original vertex. Give
all new edges negative sign. Preserve the original directions at
the ends and alternate outward and inward edges along each path.
The lengths ensure that the directions at the two ends agree for
a negative edge and differ for a positive edge. At every new vertex
the two incidences cancel. An integer flow must give the same value
to consecutive edges of a path, so it descends to the original
graph. The bridge tree has only been subdivided. Write $J$ for the
simple graph obtained this way.

\smallskip\noindent
\emph{What has to be rounded.}
Put $w_e=k$ on each outward edge and $w_e=h$ on each inward edge.
At either end of $e$ the two permitted contributions to the net
outflow are $w_e$ and $w_e-r$. Set
\[
 f(v)=\frac{1}{r}\sum_{e\ni v}w_e .
\]
This is an integer, since the numerator is congruent to
$k(d^+(v)-d^-(v))$ modulo $r$. We must subtract $r$ on exactly
$f(v)$ edges at $v$. Thus it suffices to find an $f$-factor.
For an edge in the factor use contribution $w_e-r$ at both ends,
and for the others use $w_e$. On inward edges negate the contribution
to read off the value relative to the given orientation.

\smallskip\noindent
\emph{The factor inequality.}
Write $f(U)=\sum_{v\in U}f(v)$ and let $e(U,V)$ count edges
between disjoint sets. For disjoint $S,T\subseteq V(J)$ put
$R=V(J)\sm(S\cup T)$. Let $q$ count the components $Q$ of $J[R]$
with $f(Q)+e(Q,T)$ odd. By Tutte's factor theorem \cite{Tutte}
we need
\begin{equation}\label{tutte}
 q\le B,\qquad
 B=f(S)+\sum_{v\in T}\bigl(d_{J-S}(v)-f(v)\bigr).
\end{equation}
The difference $q-B$ is even. Indeed $rf(V(J))=2\sum_e w_e$
and $r$ is odd, so $f(V(J))$ is even. Modulo two we have
\[
 q\equiv f(R)+e(R,T),\qquad B\equiv f(S)+f(T)+e(R,T).
\]

Write $w(U,V)$ for the sum of the weights on the edges between
$U$ and $V$, and $w(E(U))$ for their sum inside $U$.
Use the same convention for the weights $r-w_e$. Edges between
$S$ and $T$ cancel in the expansion
\begin{equation}\label{weights}
 rB=2w(E(S))+2(r-w)(E(T))+\sum_Q a_Q,\qquad
 a_Q=w(S,Q)+(r-w)(T,Q).
\end{equation}
The sum runs over all components of $J[R]$. We have
\[
 a_Q=rf(Q)+r e(Q,T)-2w(E(Q))-2w(T,Q).
\]
Thus $Q$ is counted by $q$ exactly when $a_Q$ is odd.

\smallskip\noindent
\emph{Counting the odd terms.}
Regard the right side of \eqref{weights} as a list of $N$ terms,
each $k$ or $h$, listing an internal edge twice. Let $m$ be the
number of terms equal to $h$. The difference $N-2m$ counts a
term $k$ as $+1$ and a term $h$ as $-1$. On $S$ this gives the
original incidence directions, and on $T$ it gives their opposites.
Thus $N-2m$ equals the sum of the imbalances on $S$ less the sum on $T$. An edge between $S$
and $T$ cancels here too, because the graph is all-negative.
Consequently
\[
 \ell=\frac{2m-N}{r}\in\mathbb Z,\qquad
 B=\frac{kN+(r-2k)m}{r}=m-k\ell .
\]
Every counted $Q$ uses at least one term $h$, since $h$ is odd
and $k$ is even. Put $Z=m-q\ge0$. If \eqref{tutte} fails, then
\begin{equation}\label{shortlift}
 \Delta=q-B=k\ell-Z\ge2,\qquad \ell\ge1.
\end{equation}

Let $b$ be the number of counted components with just one edge
leaving them. Each is a whole side of a bridge. Each such side
contains a leaf of the bridge tree, and these sides are disjoint.
Thus $b$ is at most the number of leaves. We claim
\begin{equation}\label{excess}
 Z\le2(N-2q+b).
\end{equation}
To see this, consider the $d$ terms of $a_Q$, of which $j$ equal
$h$. For a counted component $j$ is odd. When $d=1$ it contributes
zero to both sides. When $d=2$ we have $j=1$, and for $d\ge3$ we
have $j-1\le d-1\le2(d-2)$. Thus for every counted component with
$d\ge2$ its contribution $j-1$ to $Z$ is at most $2(d-2)$.
For an uncounted component the bound is simply $j\le2d$, which
also suffices for the terms from internal edges.

Combining \eqref{shortlift} and \eqref{excess} now gives
\[
 b\ge \frac Z2+2q-N
    =r\ell-\frac{3Z}{2}
    =\left(r-\frac{3k}{2}\right)\ell+\frac{3\Delta}{2}
    \ge r-\frac{3k}{2}+3.
\]
This exceeds the prescribed number of leaves. Hence
\eqref{tutte} holds and the factor exists.

\smallskip\noindent
\emph{Sharpness.}
Use the one-centre construction in \cite[Section~3]{KRTWZ}.
Join a centre to $L(r,k)+1$ vertices by single edges and to
$(k-2)/2$ more vertices by three parallel edges each. The centre
has degree $r$. Complete the other degrees to $r$ with loops,
give all edges negative sign and point all incidences outwards.
The bridge tree has exactly $L(r,k)+1$ leaves. A flow of the
stated type would give a $k$-factor. At any vertex other than
the centre the factor uses an even number of nonloop edges. Thus
the centre receives none from the single edges and at most
$k-2$ from the triples, a contradiction.

The example can even be made simple with arbitrarily large girth.
Replace each vertex by $B-v$ as in Theorem~\ref{oddcycle}. Each
copy is bridgeless, since it is at least $2$-vertex-connected.
The old bridges remain exactly the bridges, so the bridge tree is
unchanged. Subtracting the two degree sums in each copy projects
a $k$-factor to a $k$-factor of the original graph.
\end{proof}

\subsection{Comparison with the earlier lifting criterion}
How much of Theorem~\ref{lift} follows by counting the cuts in
\cite[Theorem~4.3]{JSM}? Work in one connected component. In the
given orientation, the constant residue $k$ is a flow modulo $r$.
Take zero boundary, fix no exact edge values and use the interval
$[-h,k]$ on every edge. Its only representatives of $k$ are $-h$
and $k$. The parity condition in that theorem is automatic since
$r$ is odd.

If the lift fails, \cite[Theorem~4.3, (22)--(23)]{JSM} gives
pairwise disjoint nonempty connected proper vertex sets $R_i$
with odd weights $W_i$ satisfying
\[
   \sum_i(r-W_i)\ge 2r.
\]
Each $W_i$ is a sum of one term, $k$ or $h$, for each edge leaving
$R_i$. Since $W_i$ is odd, an odd number of its terms are $h$.
If both kinds occur, $W_i\ge k+h=r$. If only $h$ occurs and there
is more than one term, then $W_i\ge3h\ge r$. Thus a positive
contribution requires a single edge leaving $R_i$ and is exactly
$r-h=k$. Each such $R_i$ contains a distinct leaf of the bridge
tree.

Write $d=r-3k/2$. The two counts give the following lower bounds
on the number of leaves in any counterexample.
\[
 \begin{array}{ll}
  \text{Direct cut estimate} & \lceil 2r/k\rceil=3+\lceil 2d/k\rceil,\\[2pt]
  \text{Sharp bound of Theorem~\ref{lift}} & L(r,k)+1=3+d.
 \end{array}
\]
The bounds agree when $k=2$ or $d\le1$. In the remaining cases,
$k\ge4$ and $d\ge2$, so $\lceil 2d/k\rceil\le\lceil d/2\rceil<d$.
For instance, at $r=13$ and $k=6$ the direct estimate requires at
least five leaves for failure. A lift always exists with at most six leaves, and there is a
counterexample with seven.

The distinction lies in what we count. The exact criterion
\cite[Theorem~4.2]{JSM} retains the full inequality. On the
all-negative subdivision, its test with vertex values $1$ on $S$,
$-1$ on $T$ and $0$ elsewhere is equivalent to \eqref{tutte}. With outward incidences
positive, the left side of its inequality is $rB$ by \eqref{weights}.
Its right side is $rq$, since the internal edges of each $Q$ contribute
even sums and $r$ is odd. Counting only positive cut
contributions discards the relation $r\mid(2m-N)$. The original orientation gives
this divisibility even when $k$ and $r$ have a common factor.
Together with the estimate on the excess $m-q$ in \eqref{excess},
it yields the sharp count.

\subsection{Integer-valued circular flows}
Following \cite{Han}, an \emph{integer-valued $(2p+1)/p$-flow}
is an integer flow with all magnitudes in $\{p,p+1\}$. The
integrality assumption here is essential to the reduction modulo
$2p+1$.

\begin{corollary}\label{circ}
Let $p\ge1$, put $r=2p+1$, and let $k$ be the even member of
$\{p,p+1\}$. If every bridge tree has at most $L(r,k)$ leaves,
then every modulo $r$-orientation admits an integer flow with
values in $\{p,-(p+1)\}$ relative to that orientation. The bound
is sharp even for existence of an integer-valued $r/p$-flow
without prescribing the orientation.
\end{corollary}
\begin{proof}
We have $k\le 2r/3$. Apply Theorem~\ref{lift}, negating the flow
if $k=p+1$. For sharpness take the same all-negative example.
At any vertex divide the incidence contributions by $p$ modulo
$r$. They become $r$ signs in $\{1,-1\}$ summing to zero modulo
$r$. Since $r$ is odd they all agree. The signs agree across each
edge as well. By connectedness and a possible global negation we
may therefore assume every edge value in the all-out orientation
is congruent to $k$ modulo $r$. This gives exactly the two values
excluded by the example.
\end{proof}

Han et al.\ \cite[Theorem~A and Theorem~4.1]{Han} proved existence
for graphs with at most one bridge. For bridgeless graphs,
\cite[Corollary~4.7(ii)]{JSM} preserves all residues and, in the
connected case, allows magnitude $p$ to be prescribed on any two
edges.

For $r=2p+1\ge5$, a different question is how to extend a partial
prescription. Suppose the graph is $3$-edge-connected and has $r+2$
disjoint frame bases (bases of the column matroid of its signed
incidence matrix). Then \cite[Theorem~7.1]{JCF} allows arbitrary
residues $\pm p$ on three distinct edges and compatible exact values
in $\{\pm p,\pm(p+1)\}$ on two of them. Corollary~\ref{circ} starts
with a full modulo orientation, allows bridges and requires no
packing of bases. It makes no additional prescriptions.

Conversely, on any signed graph, reduce an integer-valued $r/p$-flow
modulo $r$, divide by $p$ and reverse edges of residue $-1$ to obtain
a modulo $r$-orientation. Thus the bridgeless examples of
Theorem~\ref{adjacent}, with $r=2p+1$, admit an integer-valued
$r/p$-flow but no integer-valued $(r-2)/(p-1)$-flow.

\section{Three-flows and prescribed directions}\label{sec:flows}

\subsection{Keeping the original residues}
Fix a reference orientation in one connected component. A
\emph{nowhere-zero flow modulo three} assigns residues
$\phi(e)=\pm1$ with zero net outflow modulo three at each vertex.
Reversing the edges of residue $-1$ gives a modulo $3$-orientation.

DeVos et al.\ \cite[Theorem~3.2]{DeVos} proved that the existence
of $\phi$ guarantees a nowhere-zero $5$-flow avoiding $\pm3$,
with magnitude four confined to bridges.
The congruent lift preserving $\phi$ edge by edge appears in
\cite[Corollary~4.7(i)]{JSM}. When all bridges lie on one path,
\cite[Theorem~4.8]{JSM} gives a congruent nowhere-zero $3$-flow.
Failure would require three disjoint connected sets each cut off
by a single edge, yet each would contain an endpoint of the path.

The restriction on any chosen path also follows from
\cite[Theorem~4.3]{JSM}. Orient so that $\phi\equiv1$ and use
$[-2,4]$ on bridges off the path and $[-2,1]$ elsewhere.
If the lift fails, the odd weights of Section~\ref{sec:lift}
satisfy $\sum_i(3-W_i)\ge6$. A positive term requires $W_i=1$,
hence a single bridge on the path, since both endpoints of the
larger interval have magnitude at least two. The same endpoint
argument gives at most two positive terms, each equal to two.
Thus a lift exists, and bridge parity gives the stated magnitudes.
We give a direct proof by doubling bridges.

\begin{proof}[Proof of Corollary~\ref{intmain}]
Use Theorem~\ref{descent} if $r>3$ and let $\phi$ be the flow
modulo three given by any modulo $3$-orientation. When all bridges
lie on the path, the bridge tree has at most $L(3,2)=2$ leaves.
Corollary~\ref{circ} with $p=1$ gives values $1,-2$ in that
orientation, hence a lift of $\phi$ in the reference orientation.

In general, replace each bridge $e$ off the chosen path by two
parallel copies with the same sign and reference directions. Give
each copy the residue $-\phi(e)$. Their sum is congruent to
$\phi(e)$ modulo three, so all congruences are preserved. A doubled edge lies on a cycle of length two, and all
remaining bridges lie on the chosen path. Apply the first case and
add the values of the two copies when restoring each doubled edge.
This preserves the integer equations and the original residues.
In particular no restored edge has value zero.

Every bridge has even value in any integer flow on a signed graph.
Indeed, sum the equations on one side of the bridge. Each internal
edge contributes zero or twice its value up to sign. The sole cut
edge must therefore contribute an even integer. On a doubled bridge
the magnitude is at most four, hence two or four. On every other
bridge it is two.
\end{proof}

At $r=5$ this gives the restriction on flow values suggested after
\cite[Conjecture~5.4]{Han}. For every odd $r\ge3$, Han et al.\ \cite[Theorem~E]{Han} had already
proved the existence of a nowhere-zero $5$-flow.

\begin{corollary}\label{fivehalves}
Suppose the bridges of each component of a signed graph lie on a
single path. If the graph admits an integer-valued $(2p+1)/p$-flow
for some $p\ge1$, then it admits a nowhere-zero $3$-flow.
In particular this holds for an integer-valued $5/2$-flow.
\end{corollary}
\begin{proof}
Reduce modulo $2p+1$ as after Corollary~\ref{circ}, then apply
Corollary~\ref{intmain}.
\end{proof}

For bridgeless graphs this supplies the case $p=2$ left out of
\cite[Theorem~B]{Han}.

\subsection{All-negative graphs}
In the all-out orientation of an all-negative graph an integer flow
is a \emph{zero-sum flow}. The incident values at each vertex sum to
zero, counting loops twice. Akbari, Kano and Zare \cite{AKZ} proved
that every $5$-regular graph has a zero-sum $5$-flow.

\begin{corollary}\label{signed}
Suppose all degrees of a pseudograph are divisible by five.
It has a labelling by $1,-1$ with incident sums divisible by three,
and a zero-sum flow with magnitudes in $\{1,2,4\}$, with four
confined to bridges. All bridges on a prescribed path in each
component can be given magnitude two.
\end{corollary}
\begin{proof}
Point all incidences outwards in the all-negative signing. This is
a modulo $5$-orientation. Apply Theorem~\ref{descent}
and Corollary~\ref{intmain}.
\end{proof}

\begin{remark}[Why four is needed]
Take the star with five leaves and add two negative loops at each
leaf, with all spokes negative as well. This is the star example from the family
$\mathcal H_2$ in \cite[Remark~1]{Han}. Every spoke is a bridge, hence has even value. In a
nowhere-zero $4$-flow all five spokes would have magnitude two,
which makes conservation at the centre impossible. Thus the
magnitude four in Corollary~\ref{intmain} is sometimes necessary even
in the $5$-regular case.

A related star with seven positive spokes and seven negative loops
at each leaf admits a real circular $5/2$-flow
\cite[Example~7.3]{JCF}. An integer-valued $5/2$-flow would give
every spoke magnitude two, again impossible at the centre.
\end{remark}

\subsection{Ordinary graphs and prescribed pairs}
For an ordinary graph, every edge has opposite directions at its
two ends. A modulo $3$-orientation is equivalent to a nowhere-zero
$3$-flow \cite{Jaeger}. Indeed, reduce the flow modulo three and
reverse edges carrying $-1$. Conversely a modulo $3$-orientation
precludes bridges by summing imbalances on one side of a bridge,
so Corollary~\ref{circ} applies.

There is another way to use Theorem~\ref{main} when no modulo
$5$-orientation is given. On a bipartite graph, reversing the
incidence convention in one colour class turns equal directions
into opposite directions. If two ends have the same colour we
can instead route them to an extra vertex and prescribe how they
meet there.

\begin{theorem}\label{paired}
Let $J$ be a loopless multigraph with a distinguished vertex $z$, and
let some edges at $z$ be grouped into disjoint pairs. Suppose that
\begin{enumerate}
\item every vertex other than $z$ has degree five, or has degree four
and is joined to $z$ by at least one edge that is in no pair, and
\item $J-z$ has a proper vertex colouring from $\{0,1\}$ in which the other
ends of each pair have the same colour.
\end{enumerate}
Then $J$ has a modulo $3$-orientation in which each pair enters $z$ together
or leaves $z$ together.
\end{theorem}
\begin{proof}
At each vertex of degree four other than $z$ set aside one unpaired edge to $z$ and
add a loop at the degree-four vertex. This brings its degree to five.
Keep the edges of $J-z$. Replace every pair $uz,vz$ by an edge $uv$,
allowing a loop when $u=v$. Redirect each remaining unpaired edge
at $z$ to a separate new vertex carrying two loops, and remove $z$.
The result is $5$-regular. Take a $\{1,4\}$-factor by Theorem~\ref{main}.

Transfer the selection back to the incidences at vertices other
than $z$, leaving the edges set aside for last. In the first colour
class direct selected incidences outwards and unselected ones inwards. In the second class reverse the rule. On an edge of
$J-z$ the two prescriptions agree. At the other ends of a pair they
give the same in-or-out decision, as required.

Away from $z$, every degree-five vertex has outdegree one or
four. At a degree-four vertex the added loop left one or two
selected incidences among the other three. Direct the reserved
edge to give outdegree two. The imbalances sum to zero, so the
congruence holds at $z$ too.
\end{proof}

Without pairs we obtain a nowhere-zero $3$-flow under the stated
hypotheses. For Tutte's $3$-flow conjecture the direction of a
pair matters. Suppressing it to an ordinary edge would require
one edge entering $z$ and one leaving. A pair $uz,vz$ directed alike can
instead be replaced by a new vertex $w$ joined to $u,v,z$.
Make $w$ a source or sink, retaining the directions at $u,v$.
The imbalance at $z$ changes by $\pm3$.

\begin{remark}[The reverse construction]
Replace each edge $uv$ of a $5$-regular pseudograph by a pair
$uz,vz$ at one new vertex $z$. A loop gives two parallel edges.
As $J-z$ is edgeless, use one colour throughout.
By Theorem~\ref{paired} we can select each original edge whose
pair enters $z$. Each original vertex then has selected degree
one or four, recovering Theorem~\ref{main}.
\end{remark}

\subsection*{Disclosure of AI assistance}
The author used OpenAI's ChatGPT to help develop and check the
mathematical arguments and to prepare the manuscript. He directed
the research and supervised the use of ChatGPT throughout, correcting
its output where necessary. He has reviewed the entire manuscript
and takes full responsibility for its content.

\end{document}